\documentclass[12pt,letterpaper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=5.36in,textheight=8.16in,centering,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{marine}{RGB}{18,54,87}
\definecolor{teal}{RGB}{0,90,91}
\usepackage{fancyhdr}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=marine,urlcolor=teal,citecolor=teal,
pdftitle={Undecidable global quotients in smooth families of stable bundles},
pdfauthor={},pdfsubject={Vector bundles, Quot schemes and Diophantine conditions},
pdfkeywords={Stable sheaves, moduli, undecidability, sections, quiver representations}}
\pdftrailerid{}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\newtheorem{theorem}[proposition]{Theorem}
\theoremstyle{definition}
\newtheorem{example}[proposition]{Example}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\rk}{rk}\DeclareMathOperator{\End}{End}
\newcommand{\OO}{\mathcal O}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\CC}{\mathbb C}

\newcommand{\sectionlead}[1]{\par\medskip\noindent\textbf{\textcolor{marine}{#1}}\enspace}
\let\regularsection\section
\renewcommand{\section}{\clearpage\regularsection}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{marine}\LARGE\bfseries Undecidable global quotients in\\[4pt]
smooth families of stable bundles\par}
\end{center}
\begin{abstract}
For one smooth simply connected polarized projective surface over
$\mathbb Q$ we construct a fixed family of stable bundles whose
global quotients encode a complete computably enumerable set.
The parameter is an integer on a projective line. The base of each
family is the product of an elliptic curve and a projective line.
A quotient of the prescribed fibre polynomial exists on each of
two fixed opens covering this base, uniformly in the parameter.
Existence on the whole base is undecidable even after extension
to $\mathbb C$.

The relative Quot scheme is smooth and projective over the ground
field. Both the source parameter space and the space of targets
are entire components of stable sheaf moduli spaces. We identify
the scheme of global quotients with a discrete union of rational
points indexed by integer witnesses. The construction combines
a realization theorem for projective incidence schemes over a
localization of $\mathbb Z$ with an extension test for sections
through blowups. We compute the graph polynomial of every section
and exhibit a differentiable section uniform in the parameter,
including where no holomorphic section exists.
\end{abstract}
\noindent\small\textbf{Keywords.} Stable bundles, Quot schemes, quivers,
integer points, undecidability.\normalsize
\clearpage\tableofcontents\clearpage

\section{Two local quotients and a global decision problem}

Fix the smooth projective surface
\[
B=E\times\mathbf P^1,\qquad
E\colon y^2=x^3+x^2+2x
\]
over $\mathbb Q$, with the point at infinity $O$ as origin on the smooth projective model. Write $Q=(0,0)$ for a point of order two. Fix also the parameter line $C=\mathbf P^1$ with its usual integer points. A subset of the integers is computably enumerable if there is an algorithm that halts precisely on its members.

\sectionlead{Theorem A.} There is one smooth polarized projective surface $(S,H)$ over $\mathbb Q$, simply connected over $\mathbb C$, with the following property. For every computably enumerable set $D\subseteq\mathbb Z$ there are a vector bundle $\mathcal G$ on $S\times C\times B$ and a Hilbert polynomial $P$ with these properties.

\begin{itemize}
\item For every field $k$ of characteristic zero and $e\in C(k)$, the family $\mathcal G_e$ on $S_k\times B_k$ has a quotient flat over $B_k$ with fibre polynomial $P$ \textbf{if and only if} $e$ is the image of an integer in $D$.
\item There is no additional condition on the quotient. The source and every possible geometric quotient target of this fibre polynomial are slope-stable vector bundles on $S$ after scalar extension. Every geometric quotient kernel has maximal degree for its rank.
\item A quotient exists on each of the two opens obtained from $B$ by deleting respectively $(O,0)$ and $(Q,\infty)$. These local choices work over the whole parameter line simultaneously. Thus the family even has a rational quotient regular away from one fixed point for every input.
\item The relative Quot scheme $Y$ over $C\times B$ is smooth, geometrically integral and projective over $\mathbb Q$. It has geometrically connected fibres over $C\times B$ and is a product with a fixed power of $E$ over the complement of $C\times\{O,Q\}\times\mathbf P^1$. The map $Y\to C$ is smooth with geometrically integral fibres, including at infinity. We make no assertion of smoothness of $Y\to C\times B$ over the indicated divisors of the base.
\item Both $C\times B$ and $Y$ are entire connected components of projective Gieseker moduli schemes on $(S,H)$, via the source and target bundles respectively. The full determinantal Hom locus on their product is the graph of the projection $Y\to C\times B$.
\end{itemize}

Here the fibre polynomial is computed on $S$ using $H$. The Hilbert polynomial on the larger product $S\times B$ is allowed to vary. Prescribing that extra polynomial would change the decision problem. A quotient as in the first assertion means a surjection of coherent sheaves on the whole product, equivalently a section of $Y_e\to B_k$. Its target is locally free by flatness and local freeness on the fibres.

\sectionlead{Theorem B.} In the construction the scheme of global quotients with the parameter allowed to vary is a disjoint union of reduced rational points. More precisely, for a Diophantine presentation
\[
D=\{n\in\mathbb Z\mid \exists m\in\mathbb Z^l,\ f(n,m)=0\}
\]
one gets exactly one point above $n$ for every such witness $m$, with no other points. For some fixed choices of $\mathcal G,P$, the decision on integer inputs is computably enumerable complete even over $\mathbb C$, and no computable function of the input bounds the least degree of a successful section. This holds even on a computable sequence of parameters for which $Y_e$ is smooth and geometrically integral.

\sectionlead{One fixed family suffices on integer inputs.} One can fix $\mathcal G,P$ once so that every computably enumerable subset of $\mathbb Z$ is realized on some arithmetic progression $e=2^j(2m+1)$ with $m\in\mathbb Z$. Each such progression can be chosen to consist entirely of parameters with smooth geometrically integral $Y_e$.

These statements distinguish rational sections from regular ones. The work of Kim and Roush on rational sections over a complex function field of two variables is described in Poonen's account~\cite{Poonen}. Here the generic fibre has a rational point. Blowups above two elliptic fibres of the base impose the arithmetic constraint on extending a section everywhere. In particular, the proof does not require any undecidability conjecture over the rationals.

\subsection{Plan and realization theorem}

Sections 10--12 give the section construction, including the argument that no unintended quotients or infinitesimal motions remain. They can be read first using the following realization theorem. Its proof occupies Sections 2--9. The geometric step also retains information in mixed characteristic, which explains why we state it over an arithmetic base.

There is an integer $N_0>0$ and one smooth projective polarized surface $(S,H)$ over $A=\mathbb Z[1/N_0]$ with geometrically connected fibres and simply connected complex fibre for which the following statements hold. Put $U=\operatorname{Spec} A$. We can and do take $N_0$ to be the product of the primes up to some fixed bound at least five.

\sectionlead{Theorem 1. Realization in mixed characteristic.} Let $B,X,Y$ be projective $U$-schemes with morphisms $X\to B$ and $Y\to B$. Let $R$ be any closed subscheme of $X\times_B Y$. There is a bundle $G_0$ on $S$, slope-stable and rigid on every geometric fibre, with three Hilbert polynomials such that
\[
\operatorname{Quot}^{P_B}_{S/U}(G_0)\simeq B,\qquad
\operatorname{Quot}^{P_X}_{S/U}(G_0)\simeq X,\qquad
\operatorname{Quot}^{P_Y}_{S/U}(G_0)\simeq Y .
\]
These are the whole relative Quot schemes, with every coherent quotient of the given polynomial allowed. The three pairwise flag schemes, in the indicated order, are the graphs of the two morphisms to $B$ and the prescribed relation $R$. The three-step flag scheme is $R$ as well. The identifications respect projections and arbitrary base change. No flatness assumption is made on any input.

All geometric quotient targets are slope-stable bundles, and the kernels have maximal degree among subsheaves of their ranks. The target maps identify the three schemes with open and closed subschemes of the respective \textbf{relative projective Gieseker moduli schemes}. On each pair of these loci the full determinantal locus of nonzero maps, from the earlier bundle to the later one, is exactly the specified flag scheme. Every nonzero geometric map there is surjective and unique up to scalar.

In particular, every projective $U$-scheme occurs as an entire Quot scheme and as an open and closed moduli locus on this fixed surface. This includes vertical schemes with arbitrary powers of primes in their structure sheaves. For instance $\operatorname{Spec}(A/p^m)$ at any prime $p\nmid N_0$ gives an isolated geometrically rigid stable bundle in the special fibre that lifts through $p^m$ but cannot lift through $p^{m+1}$. Indeed the moduli point of any lift over a local Artin ring must stay in its open and closed locus, and the universal quotient supplies the lifts that exist. Thus even at a point with zero tangent space over the residue field, the obstruction to lifting in mixed characteristic can first appear at any prescribed order.

For the application one needs the following consequence over $\mathbb Q$. Every morphism $Y\to L$ between projective schemes over $\mathbb Q$ is the entire relative Quot projection of a family of stable bundles over $L$ on the same surface $S_{\mathbb Q}$. To see this, extend its graph to a projective model over $U$ by taking its scheme-theoretic closure in the product of projective embeddings and use projection to the closure of $L$. In Theorem 1 use this last closure for the base, the graph closure for the first scheme above it, and the base itself for the other scheme above it. Take their full relative product for the relation. Restrict to the generic fibre. The two-step flags starting with the universal quotient over $L$ represent precisely the relative Quot functor of that universal quotient. They form the given graph. The corresponding open and closed loci in moduli and the Hom graph restrict as claimed. Here one can use the stable moduli presentation under base change, with closedness in the projective moduli space also following from properness of the parameter schemes. The surface was fixed before choosing the morphism. In Sections 2--9 the letters $B,X,Y$ have the local meanings of Theorem 1.

\subsection{Comparisons and the role of regularity}

Kim and Roush \cite{KR} use elliptic curves to represent arithmetic
over $\CC(t_1,t_2)$. Poonen \cite{Poonen} explains their work
in the language of rational sections. A rational section over an
integral base gives a point over its function field, and such a
point spreads to a section on a dense open. Here this test always
succeeds. The condition carrying information is regular extension
over two specified closed points on a surface.

There is a dimension constraint on this approach. For a proper
morphism to a smooth integral curve every rational section extends
uniquely. Indeed the local rings at the missing closed points are
discrete valuation rings. Properness gives a section on each
local ring, finite presentation spreads it to a neighborhood, and
separatedness identifies the sections on overlaps. On a surface,
extension still holds at the generic points of divisors. A
codimension-two obstruction remains possible. In Section 10 we
make it equivalent to a prescribed condition on first derivatives
of a pointed map of elliptic curves.

On the moduli side, Vakil \cite{Vakil} proves a universality theorem
for singularities, up to smooth equivalence, with stable sheaves
among the applications. The earlier evaluation-kernel construction
of Ganz \cite{Ganz} realizes complex projective schemes as open
and closed stable bundle loci on surfaces. There the surface can
have Picard group generated by the hyperplane class and ample
cotangent bundle. We use a different kind of surface. It has many
line bundles of degree zero for an auxiliary polarization. Their
pairings give independent control of the degree increments in
a Boolean diagram. We fix this surface before specifying either
the projective schemes or their morphisms.

Reineke \cite{Reineke} obtains projective varieties as quiver
Grassmannians, and Hille \cite{Hille} explains a scheme-theoretic
approach through Hilbert schemes and representations. Ringel
\cite{Ringel} treats the role of a fixed wild acyclic quiver.
Here one needs three prescribed ranks in \emph{one} representation.
Each rank has to recover its projective scheme, and inclusion
between subspaces has to give the prescribed morphisms and closed
relation. Next the encoding must survive deformations of the
whole quotient representation, in which its matrices can vary.
Finally one must recognize the resulting subobjects among
arbitrary coherent subsheaves of a bundle. Sections 2--9
treat these three requirements separately.

We use standard constructions for Hilbert and Quot schemes
\cite{Nitsure,HL}, and the relative moduli theorem of Langer
\cite{Langer}. In particular the word \emph{entire} concerns
a fixed Hilbert polynomial. No boundedness hypothesis is imposed
on the polynomials of graphs of sections.

\subsection{Reading the proof}

Readers interested in the arithmetic construction can take the
consequence of Theorem 1 stated above as input and proceed directly
to Section 10. The blowups and section calculation through
Section 11 do not require sheaf moduli. Section 12 then applies
Theorem 1 once to identify the resulting decision problem with the
one for stable bundles. Section 16 computes the graph polynomials
and Section 19 compares differentiable and holomorphic sections.
Section 20 gives a second parameter and establishes the complexity
of Zariski density on the resulting family of parameter lines.

The other applications use the realization theorem independently.
Sections 13--15 encode localization conditions on factorizations.
They use a different base and a separate choice of quotient
families. Sections 17--18 allow arbitrary coefficients in a field
extension and determine the minimum dimension of the source
deformation space for a prescribed pair of Quot schemes with a
closed relation.

\sectionlead{Conventions.} We work over $A$. A subspace in families is a locally direct summand with locally free quotient. Geometric fibre arguments use an algebraically closed field $\Omega$. All finite lists of equations defining projective schemes can be taken with integer coefficients by clearing powers of $N_0$, which are units in $A$.

\section{Three ranks and all incidences}

Embed $B,X,Y$ in projective spaces of lines in $U_B,U_X,U_Y$. After high Veronese embeddings their own equations can be taken quadratic and those of the three desired pairwise relations bilinear. Indeed, choose homogeneous equations and use the Segre embedding for equations in a product. Multiply each by all monomials needed to reach the chosen degrees in its blocks. This preserves ideal sheaves because on each standard open one multiplier is a unit in the local trivialization. The resulting equations become linear or bilinear in the new coordinates. Replace each linear equation by all its products with coordinates. The Veronese ideal is generated by quadrics since products of degree-$d$ monomials with the same multidegree are related by exchanges between pairs of factors, and grouping by multidegree gives every relation.

\subsection{Equations by arrows}

For a scheme in $\mathbf P(V)$ given by quadrics take vertices $V$ and $V\otimes V$. Include arrows from the second to the first contracting either factor against every coordinate functional. Add a one-dimensional sink, with one arrow from the second vertex to the sink for each equation. Use a linear functional evaluating to the quadratic on $v\otimes v$, without any division by two. With ranks one at the first two vertices and zero at the sink the resulting subrepresentations are precisely the desired scheme. Indeed, if the first line is $x$, the other must lie in the intersection of $V\otimes x$ and $x\otimes V$. By splitting locally this is $x\otimes x$, and inclusion of two subbundles of equal rank is equality. The arrow conditions at the sink are exactly the quadrics. Keeping the whole tensor module and using a sink ensures that imposing equations commutes with nonflat base change.

Use these vertices for $B,X$ with a common sink. To impose the graph equations for $X\to B$ add a vertex $U_B\otimes U_X$ with contractions to both spaces and arrows to the sink evaluating all bilinear equations. When both variables are active use a line at this vertex. It is forced to be the product of the two lines by the same argument. For $Y$ use the dual of the construction for an individual scheme, with its own sink, reversing arrows and dualizing spaces. Taking annihilators gives hyperplanes at the two main vertices and the full space at the dual sink.

For both $i=B,X$ add $P_i=U_i\oplus U_Y^*$ with arrow $U_i\hookrightarrow P_i$. Also add $Q_i^*$ with $Q_i=U_Y\oplus U_i^*$ and arrow $Q_i^*\twoheadrightarrow U_Y^*$ dual to the natural inclusion. For each bilinear equation $b$ on $i\times Y$ defining the graph of $Y\to B$ or the relation $R$ respectively, introduce a fresh copy of $P_i$ with arrows
\[
Q_i^*\xrightarrow{T_b^{-1}}P_i^{\rm copy}\xrightarrow{1}P_i,\qquad
T_b(u,\alpha)=(b(u,-)+\alpha,u)\in U_Y^*\oplus U_i.
\]
This is invertible even when $b=0$. Use three rank vectors.

\begin{itemize}
\item At level $B$ activate only the $B$ lines and their added line in $P_B$ and all its copies. Give every other vertex rank zero.
\item At level $X$ keep both sinks at rank zero and activate both the $B,X$ lines, the graph lines joining them and their added lines in both $P_i$ and all copies. Use rank zero on the dual side.
\item At level $Y$ use the full spaces on the $B,X$ side including their sink and both $P_i$, apart from the fresh copies. Use hyperplanes at all fresh copies, at $Q_i^*$ and at the main dual vertices, and the full space at the dual sink.
\end{itemize}

At either lower level each active copy is forced equal to its line by the identity arrow. At the top level the subspace at $Q_i^*$ is the inverse image of the hyperplane $y^\perp\subset U_Y^*$, and each copy has exactly its image under $T_b^{-1}$. Thus inclusion at that copy imposes $b(x_i,y)=0$. The three subrepresentation schemes are $B,X,Y$. Containment from $B$ to $X$ imposes the graph by equality of the shared lines. From $B$ to $Y$ it imposes exactly the graph equations. From $X$ to $Y$ it imposes $R$ and equality of the two base images, already true on $R$ as a scheme. The middle point of a compatible pair at levels $X,Y$ determines a unique base point. All arguments work in families. Add isolated one-dimensional vertices of subranks $(0,1,1),(0,0,1),(0,0,0)$ to make all rank increases strict and leave an unused dimension.

\subsection{From many vertices to two operators}

Order the vertices. For each vertex space $V_i$ take a distinct prime $\ell_i$, set $w_i=\ell_i-1$ and require
\[
w_i>\sum_{j<i} w_j\dim V_j .
\]
Also require $w_i$ at least the number of arrows from $i$ to any single other vertex. There are no loops. On the direct sum of $V_i\otimes C_i$ with
\[
C_i=A[t]/(1+t+\cdots+t^{\ell_i-1})
\]
let $A_0$ be multiplication by $t$. For $B_0$ use the diagonal block which takes the last coefficient in the power basis to the first position. On an off-diagonal block assign the different arrows distinct input positions and add their outputs in the first target position.

The polynomials are pairwise comaximal. In a common quotient $t$ has both prime powers $t^{\ell_i},t^{\ell_j}$ equal to one, hence $t=1$ and both distinct primes vanish. The Chinese remainder projections split every invariant subbundle, including its quotient. On each block the powers of $t$ applied to the first vector give a basis. The last-coordinate functional precomposed with those powers gives a dual-space basis by triangularity after reversing order. Thus the diagonal block and powers generate every matrix unit on $C_i$ by projection and composition. The invariant pieces are exactly $W_i\otimes C_i$ for subbundles $W_i\subset V_i$. The off-diagonal blocks say exactly that the arrows preserve the $W_i$. The total rank determines all the subranks by inspecting the last differing digit. These operations preserve and reflect inclusions. Write $d$ for the ambient dimension and $0<a_0<a_1<a_2<d$ for the three total ranks.

\subsection{Two tests of the construction}

It is useful to check two cases where arguments with geometric
points would lose information.

\begin{example}[A vertical point]
Let $p$ be a prime not inverted in $A$. In the projective space
of lines in $A$ use the homogeneous equation $p^m x^2=0$ with
$m\ge1$. Its scheme is $\Spec A/(p^m)$. Both the first and tensor
vertices have rank one throughout, so both required lines are
their ambient spaces. The map to the sink is multiplication by
$p^m$. On a ring $D$ under $A$, the zero rank at the sink imposes
precisely $p^m=0$ in $D$. This condition persists when the
representation is compressed into two operators. Even if $p$
equals one of the primes $\ell_i$, no diagonalization is used.
The matrix units are obtained integrally. For example the pairing
of $t^i$ with the last-coordinate row after multiplication by
$t^j$ vanishes for $i+j<w_i-1$ and equals one for
$i+j=w_i-1$. This is the triangularity needed in the argument.
\end{example}

\begin{example}[Infinitesimal incidence]
On two copies of the projective line over a field, prescribe
the square of the diagonal equation. On finite charts it reads
$(u-v)^2=0$. Over $k[\epsilon]/(\epsilon^2)$ the two points with
coordinates $0,\epsilon$ satisfy it. Over
$k[\epsilon]/(\epsilon^3)$ they do not. After quadratic Veronese
embedding the equation is bilinear in
$(1,u,u^2)$ and $(1,v,v^2)$. The subspace inclusion at the copy
belonging to that equation is exactly the vanishing of
\[
           (1,u,u^2)
           \begin{pmatrix}0&0&1\\0&-2&0\\1&0&0\end{pmatrix}
           (1,v,v^2)^t.
\]
This is valid in characteristic two as well. Thus even a single
inclusion between selected subspaces can record a nonlinear
condition on the original parameters.
\end{example}

\section{A tensor square forces rigid integral coordinates}

We need one finite graph of maps with relations between integer linear combinations of paths, independent of the ranks, coefficients and residue characteristics. Use a distinguished line $o$, a vertex $W$ of rank $N$ and a vertex $T$ of rank $N^2$. The following construction supplies any fixed number of prescribed permutations and diagonal subset projections on $W$. Their choices can vary with the data. We prove rigidity over an arbitrary local Artin $A$-algebra, allowing mixed characteristic.

Use a list of operators $P$ on $W$ consisting of the forward shift $S_+$, the backward shift $S_-$ and all the desired permutations and projections. Shifts have zeros at their ends. For each $P$ include two operators $P_1,P_2$ on $T$. Use maps
\[
e:o\to W,\quad f:W\to o,\quad
i_1,i_2,\delta:W\to T,\quad h:T\to o .
\]
Impose the following relations for every $P$ and every pair $P,Q$ in the list.
\[
\begin{gathered}
P_1Q_2=Q_2P_1,\qquad P_j i_j=i_jP\quad(j=1,2),\\
\qquad i_1e=i_2e=\delta e,\qquad
\delta P=P_1P_2\delta .\end{gathered}
\]
Also impose
\[
fe=1,\qquad fS_+=0,\qquad hi_1e=1,\qquad
h(S_+)_1=h(S_+)_2=0 .
\]
For our integral solution use the coordinate basis $v_0,\dots,v_{N-1}$ of $W$, $e(1)=v_0$, $T=W\otimes W$, and let $P_j$ act on the $j$th factor. Insert $W$ in the respective factor by $i_j$, using $v_0$ in the other. Set $\delta(v_i)=v_i\otimes v_i$ and use the first coordinate rows for $f,h$. All relations hold since the chosen matrices send each basis vector to a basis vector or to zero.

In a deformation, choose a generator of $o$ and write $v_i=S_+^i e(1)$ for $0\le i<N$. These vectors form a basis by reduction. The $N^2$ vectors
\[
t_{ij}=(S_+)_1^i(S_+)_2^j i_1e(1),\qquad 0\le i,j<N,
\]
likewise form a basis. In these frames $P_1$ acts on the first index by the matrix of $P$. Indeed commute it past $(S_+)_2^j$ and use $P_1i_1=i_1P$. The same proof works for $P_2$ using $i_2e=i_1e$. This identifies the two actions even before the matrix of the shift is known. Also $\delta(v_i)=t_{ii}$ by iteration. For a column $Pv_i=\sum_j a_jv_j$ the relation for $\delta P$ gives
\[
\sum_j a_j t_{jj}=\sum_{j,l} a_ja_l t_{jl}.
\]
Each $a_j$ is idempotent, hence equals its prescribed zero or one in a local ring. This works also for the last column of the forward shift. The frames determine $i_1,i_2,\delta$, and the last row equations determine $f,h$. Every matrix is now fixed. A change of the generator of $o$ rescales both frames by the same scalar.

These vertices are generated by $o$. Conversely a subrepresentation missing $o$ vanishes on both vertices because the rows $f S_-^i$ and $h(S_-)_1^i(S_-)_2^j$ extract every coordinate. This distinction will ensure that the degree equality case recovers precisely a freely chosen invariant subspace.

\subsection{Producing arbitrary integer matrices}

Let $C$ be any integer matrix of size $d$ and allow padding to size $N$. Use one position, called a wire, for each of the $|C_{ij}|$ copies of the contribution from coordinate $j$ to coordinate $i$. Order the input positions in $d$ consecutive groups, one per column, and the output positions in $d$ consecutive groups, one per row. Include one unused position for each empty group and add unused positions to reach the same $N$ on each side. We may take $N$ arbitrarily large above these two requirements, assigning extra positions to the last group.

In either ordering let $F$ project onto the first positions of the groups and let $P$ permute the first $d$ standard vectors onto these positions in order. The matrix
\[
R_F=(1-(1-F)S_+)^{-1}FP
\]
repeats the first $d$ input coordinates on their groups and ignores the others. Indeed the defining recursion restarts at each first position and copies the preceding value elsewhere. The inverse exists because the shift with resets is strictly lower triangular. Using $S_-$ and $P^{-1}$ gives the transpose explicitly as $P^{-1}F(1-S_-(1-F))^{-1}$. Choose a permutation $J$ taking input wires to the corresponding output wires, matching the unused positions arbitrarily. Let $E_+,E_-$ be diagonal projections selecting the positive and negative output wires, with no unused positions selected. Then
\[
R_{\rm out}^{\,t}(E_+-E_-)J R_{\rm in}
\]
is $C$ padded by zeros. This formula uses a fixed number of projections, permutations and inverse variables. Every integer in an entry of $C$ is accounted for by repeated wires. Only the dimensions and the rigid choices depend on $C$.

Apply the formula twice on $W$ to $A_0,B_0$, whose matrices have integer entries by the power basis and the choice of equations. Take $N>2d$ sufficiently large. Treat all inverse variables by imposing both inverse identities, and all expressions as equations defining the output operators. For a rigid projection $J_0$ onto the final $N-d$ coordinates, use as our list of five operators
\[
A_1,\quad B_1,\quad J_0,\quad J_0 S_+J_0,\quad J_0 S_-J_0 ,
\]
where the first two are the computed matrices padded by zeros. The projection splits an invariant subbundle and the two shifts on the last block generate all matrix units there. Indeed one minus the forward shift times the backward shift on the block selects its first position. Thus this block is either absent or full on each fibre. At the three ranks in Section 2 it must be absent, including over nonreduced tests by local freeness of the summands.

Include one final vertex $Z'$ with an arrow $\pi:W\to Z'$ and five loops. For each operator $A$ in the list and its loop $A'$ require $\pi A=A'\pi$. For an invariant space $K$ let $M_K$ be the representation with $Z'=W/K$, $\pi$ the natural quotient, and the induced loops. All choices outside this vertex are the same. In particular $M_0$ uses the identity. The representations are generated by $o$.

The map $\pi$ stays surjective on deformations, so the only data left after fixing the frame are its invariant kernel. This gives a natural bijection between isomorphism classes of deformations of $M_K$ over local Artin rings and deformations of $K$ as invariant subspace. In particular $M_0$ is rigid. The universal quotients give actual families over $A$. In a common frame a morphism $M_K\to M_{K'}$ over such a ring is exactly a scalar $z$ satisfying
\[
zK\subset K'.
\]
Indeed the map on $o$ determines all others by generation, and conversely that scalar induces the required maps. A unit scalar gives a surjection at each vertex and exists exactly for an inclusion. Every subrepresentation of $M_0$ missing $o$ is zero except at $Z'$, by the return maps above. It is precisely the kernel of $M_0\to M_K$ for an invariant space $K$.

The list of operators requested on $W$ has fixed length. Every expression involved uses fixed equations, even though their chosen solutions depend on the input. In particular the lengths of the paths used to prove generation need never enter the defining equations.

\subsection{What remains fixed when a matrix entry grows}

Consider the integer matrix
\[
                      \begin{pmatrix}2&-1\\0&0\end{pmatrix}.
\]
One choice has two positions for the first input group and one
for the second, with two extra unused positions in the latter
group. The output groups have sizes three and two. Order the
three used positions as the two positive copies followed by the
negative copy on both sides. The repetition map sends
$(x,y,0,0,0)$ to $(x,x,y,y,y)$. The signed projection gives
$(x,x,-y,0,0)$ and transposed output repetition gives
$(2x-y,0,0,0,0)$. The two zeros in the unused positions allow
extra coordinates without changing the map.

For an entry $q$ in place of $2$, take $|q|$ copies with the
appropriate sign and extend the unused part if necessary. At no
point does the defining system need $|q|$ new arrows. For
instance the inverse in the expression for $R_F$ can always be
introduced by one variable $D$ and the two product equations
\[
 \bigl(1-(1-F)S_+\bigr)D=1,\qquad D\bigl(1-(1-F)S_+\bigr)=1 .
\]
This observation is essential when passing to a fixed surface.
A presentation whose length grew with $q$ would also enlarge
the poset used for that surface.

The argument for rigidity is local at the chosen representation.
It makes no claim that other choices of the permutation and
projection matrices exhaust the representation scheme. When a
quotient of the final bundle is considered, its source will be
fixed at precisely this representation. This is why the global
argument below classifies subsheaves of the source before using
local deformation theory.

\subsection{Maps with zero reduction}

For later use consider the formula for morphisms when the
coefficient ring is $D=k[\epsilon]/(\epsilon^2)$. Suppose
$K,K'$ are invariant direct summands with the same reduction,
but are distinct deformations of it of equal rank. Then
$\epsilon K\subset K'$ because a vector of $K$ agrees modulo
$\epsilon$ with one of $K'$. No unit $z$ can satisfy $zK\subset K'$,
since such an inclusion of summands of equal rank would imply
equality. The module of morphisms $M_K\to M_{K'}$ in this case
is the ideal $(\epsilon)$ and all its elements reduce to zero.

This case occurs already for a projective line of choices.
Take the two operators constructed in Section 2 with a parameter
scheme $\PP^1$ at one of the selected ranks and use the points
$0,\epsilon$ in a finite chart. The reconstruction of the
subbundles is inverse on families, so the resulting two
deformations are distinct. Thus on infinitesimal test rings
the bare presence of a nonzero morphism is weaker than the
condition detected by the flag scheme. The comparison with
a determinantal ideal in Section 9 will use morphisms nonzero
on the residue field.

\section{From equations to a fixed poset}

We will use diagrams on finite posets, with one map for each comparable pair, preserving identities and composition. Some maps are marked and required to be isomorphisms. We require the following generation property. A subdiagram preserved also by the inverses of the marked maps and containing the distinguished line is the whole diagram.

\subsection{Removing addition}

Convert the system of Section 3 to relations $gf=h$ on arrows, allowing identities. Introduce intermediate arrows for products. Move negative terms across each equality and perform addition two terms at a time. For $a,b:U\to V$ use an extra vertex of dimension $2\dim U$ with arrows $i_j:U\to U\oplus U$ and $p_j:U\oplus U\to U$ for $j=1,2$. Impose $p_j i_j=1$ and $p_j i_k=0$ for $j\ne k$. Every zero arrow is represented by a composite through a vertex of dimension zero. The combined inclusions and projections are inverse by the dimension choice, also over local Artin rings since a square matrix with a left inverse is invertible. Impose $p_j\Delta=1$ and $r i_1=a,\ r i_2=b$. Then $r\Delta$ supplies $a+b$. Equality of two arrows is composition with an identity. The extra spaces and maps are determined up to canonical isomorphism given the original representation. The new vertices are generated by the inclusions, so generation is retained.

\subsection{Three levels}

Make three vertices $x_0,x_1,x_2$ for each vertex $x$. For each arrow $a:x\to y$, including one identity at each vertex, make edges $a_{ij}:x_i\to y_j$ for $0\le i<j\le2$. Mark the identity edges as invertible. For each equation $ba=c$ make a triangle with edges $a_{01},b_{12},c_{02}$ and impose commutativity. Include also triangles for the two unit laws for every arrow, including identities. Identifying the three copies along the marked edges is consistent by the identity triangles. The two unit triangles give equality of the three copies of each arrow. We recover exactly the original system. This construction uses distinct edges even when their endpoints agree.

Let $P$ be the poset of all these vertices, edges and triangles ordered by face inclusion. A triangle has three distinct vertices and three distinct edges, by level. No identification merges two faces of a single triangle. Its lower interval is therefore the usual nonempty face poset of a triangle. Assign to a cell the space of its last vertex, meaning the vertex of largest level. For each face inclusion use the map between the two last vertices in the larger cell, or the identity if they agree. These maps compose by commutativity. Mark all inclusions from the last vertex to its cell and the inclusions from the initial vertex to an identity edge.

Conversely, in a diagram on $P$ identify each cell with its last vertex via the marked map. The other endpoint of an edge supplies its arrow. In particular, for an identity edge both endpoint inclusions are marked, so the recovered arrow is invertible. In a triangle with vertices $x_0,y_1,z_2$ the two edges ending at $z_2$ map by the identity into the triangle after identification. The remaining edge maps by $b_{12}$, as follows by composing from $y_1$. Composing from $x_0$ gives precisely $b_{12}a_{01}=c_{02}$. Thus no additional arrows are free. A subdiagram preserved by marked inverses corresponds to subspaces at the original vertices preserved by the original arrows. The generation property follows, using $o_0$ for the distinguished line.

All identifications above are functorial up to isomorphism, use finite diagrams independent of the dimension choices, and work over arbitrary local Artin test rings. Marked maps remain invertible under any deformation. In particular the point separation and deformation conclusions of Section 3 hold for the diagrams on $P$ even when taking deformations in the category of all diagrams.

\section{Boolean diagrams and a rank estimate}

Write $\mathcal K$ for the poset of nonempty chains in $P$, ordered by inclusion. Its elements have sizes one, two or three and will be called vertices, edges and triangles in this section. It is an order-convex subset of the Boolean lattice on the elements of $P$. Pull back a diagram along the maximum map $\sigma\mapsto\max\sigma$. Thus for a chain $\sigma$ the inclusion of the singleton $\{\max\sigma\}$ into $\sigma$ gives an isomorphism.

This step is reversible on deformations. Identify each chain with its maximum by that isomorphism. From the edge $\{x,y\}$ recover the arrow $x\to y$ when $x<y$ in $P$. Composing into $\{x,y,z\}$ from each vertex for $x<y<z$ forces the maps on its faces and exactly the composition law for this triple, just as in Section 4. In particular marked comparisons of $P$ can be recognized on these edges.

\subsection{Morphisms and subobjects}

Each change of diagram so far preserves and reflects all morphisms between the objects under consideration, also over local Artin rings. In the addition step commuting with the inclusions forces the direct sum of the old maps on the extra vertex. All composites commute automatically. In the remaining steps the isomorphisms to chosen copies or last vertices force the maps on those copies, and commutation on the remaining edges is exactly the original requirement. In particular all steps preserve vertexwise surjections and their kernels. For subdiagrams the same reverse procedure works provided the identifications restrict to isomorphisms, including the inverses of the marked arrows. At an addition vertex the projections and inclusions then force exactly the direct sum of the two subspaces.

\subsection{Weights on chains}

First give each triangle weight $-2$ and each edge weight $-4$. Assign positive contributions to the singleton weights as follows.

\begin{itemize}
\item For each triangle add two to its last vertex.
\item For each edge $x<y$ unmarked in $P$, add four to $y$.
\item For each marked edge add two to each endpoint.
\item Add one to the distinguished vertex $o_0$.
\end{itemize}

Call the resulting singleton weights $t_x$, allowing zero. The total weight times dimension, summed over all chains, is one by cancellation on the indicated isomorphisms.

For a subdiagram, pair each negative contribution of two with its positive counterpart at a singleton. Each pair gives a nonpositive sum. Indeed the indicated map from the singleton to the chain is an isomorphism on the full spaces. If the weighted sum of subdimensions is positive, integrality forces the distinguished line to be present and every paired dimension to agree. The subspaces on chains are then identified with their last vertices. Subspaces at vertices respect all arrows of $P$ and the inverses of its marked maps, since both endpoints of each marked edge give equalities. Generation implies fullness. Thus every proper subdiagram has weighted sum at most zero. Moreover every pair has even contribution. Equality at zero therefore requires absence of the distinguished line and equality in every pair. Equivalently we have a subrepresentation of the original system missing $o$, pulled through the steps above.

\subsection{Making the weights affine on a Boolean lattice}

The surface construction will allow only weights of the form $\theta_I=\theta_*+\sum_{i\in I}u_i$. We enlarge the lattice by a fixed finite number of coordinates. Choose an integer $l$ so large that
\[
4l+2-2\deg(x)\ge t_x+2
\]
for every singleton, where $\deg(x)$ counts incident edges of $\mathcal K$. On the original coordinates use the weight $6l+4-(2l+2)|I|$, giving $4l+2,2l,-2$ on the three sizes.

For each edge $e=\{x,y\}$ introduce a fresh coordinate $k_e$ of coefficient $-(4l+4)$. Add copies of $\{x\},\{y\},e$ with $k_e$ adjoined, copying their diagram and using identity vertical arrows. The weights in the copy are $-2,-2,-2l-4$. This changes the effective edge weight to $-4$ and lowers the singleton weights by twice their degrees. For each singleton add one more private coordinate and just the copy of that singleton with identity vertical arrow. Choose the coefficient so that the copy has weight $t_x-(4l+2-2\deg(x))\le -2$. The effective weights are now precisely those above.

The enlarged set of indices is order-convex. An interval ending at a copy and starting at an original index lies entirely in the original downset of that cell and its copy. Indices with distinct private coordinates are incomparable. Extend the diagram by zero everywhere else in the full Boolean lattice. Order-convexity ensures functoriality. No new deformation parameters occur. Zero spaces stay zero and each vertical isomorphism persists, forcing the copied maps by commutativity. This gives one fixed number $m$ of Boolean coordinates and fixed integral affine weights. Neither depends on the input. Morphisms and vertexwise surjections are preserved and reflected as before via the identity vertical maps.

For any subdiagram the dimensions on a copy dominate those below it, and every copy weight is strictly negative. Hence its weighted sum is bounded above by that on the original chains with the effective weights. If the original part is full then so are all copies. We conclude, for every diagram $V$ constructed above,
\[
\sum_I\theta_I\dim V_I=1,\qquad
\sum_I\theta_I\dim W_I\le0\quad\text{for every proper subdiagram }W_\bullet.
\]
Equality at zero for a proper subdiagram requires equality also in every comparison with a copy, since all copy weights are negative. Thus the equality subdiagrams of $M_0$ are exactly the kernels of $M_0\to M_K$ from Section 3 transported through the diagram construction.

\subsection{Arbitrary subspaces}

For arbitrary subspaces $W_I\subseteq V_I$ and each cover arrow $I\to J$ put
\[
\delta_{IJ}=\dim((f_{IJ}(W_I)+W_J)/W_J),\qquad
\Delta=\sum_{I\to J}\delta_{IJ}.
\]
Generate a subdiagram $\widehat W$ by taking at each vertex the sum of the images from all smaller or equal vertices. On one directed path the image of the initial subspace modulo the final subspace has dimension at most the sum of the arrow discrepancies along the path. This follows by induction since postcomposition cannot increase the dimension of an error space. There is just one composite for each comparable pair. Thus $\dim\widehat W_I-\dim W_I\le 2^m\Delta$. For a proper collection of subspaces, meaning at least one is proper, we obtain
\[
\sum_I\theta_I\dim W_I\le B\Delta,\qquad
B=1+2^m\sum_I|\theta_I|.
\]
Indeed when $\Delta=0$ we have a proper subdiagram. Otherwise the generated subdiagram has weighted sum at most one, and $1\le\Delta$. This estimate is independent of every vertex dimension.

\subsection{A bound depending only on the incidence of the lattice}

For clarity one can improve the discrepancy estimate by counting
only the pairs of comparable vertices through which a given
error can propagate. Choose a directed path $\gamma_{KI}$ for
each $K\subseteq I$. For a cover arrow $e$ put
\[
 c_e=\sum_{\substack{K\subseteq I\\e\in\gamma_{KI}}}
                 \max(0,-\theta_I).
\]
Then the same estimate holds with $B=1+\max_e c_e$.
Indeed
\[
 \dim\widehat W_I-\dim W_I
 \le\sum_{K\subseteq I}\sum_{e\in\gamma_{KI}}\delta_e .
\]
Only negative terminal weights can increase the weighted sum
when one passes from $\widehat W$ back to $W$. Multiply by their
absolute values and sum. For $\Delta>0$ the resulting upper bound
is $1+\sum_e c_e\delta_e$, which proves the assertion. The case
$\Delta=0$ follows from stability of the diagram as before.
This sharper version also works for any finite poset diagram
with the indicated stability inequalities. It suffices that the
composite attached to a comparable pair be independent of the
path. No dimension of a representation occurs in the coefficients.

\section{A fixed surface for a Boolean diagram}

In this section we work on geometric fibres over $\Omega$. A Boolean diagram consists of spaces $V_I$ indexed by subsets of $\{1,\ldots,m\}$ and maps $f_{IJ}$ along arrows $I\to J=I\cup\{i\}$, with every square commuting. Take $m\ge2$, adding unused coordinates if necessary. The number of axes and the integer weights
\[
\theta_I=\theta_*+\sum_{i\in I}u_i
\]
are fixed. All ranks may vary. We give the geometric construction and a uniform slope estimate.

\subsection{The line bundles and the cuts}

Let $T$ be the blowup of the plane at three distinct points. Write $P$ for the pullback of a line and $E_i$ for the exceptional curves. Put
\[
L=\mathcal O_T(E_1-E_2-E_3),\qquad A=tP-2E_1-E_2-E_3,
\]
where $t$ is large enough that $A$ is ample, by relative ampleness of the negative weighted exceptional divisor. Then $A\cdot c_1(L)=0$. Neither $L$ nor its inverse has sections. Indeed any effective divisor of zero $P$-degree is supported on the exceptional curves. Serre duality gives vanishing of both second cohomology groups, since $K_T\pm c_1(L)$ have negative $P$-degree. As $T$ is rational, $\chi(\mathcal O_T)=1$ and the higher cohomology of $\mathcal O_T$ vanishes. Using $c_1(L)^2=-3$ and $K_T\cdot c_1(L)=1$, Riemann--Roch gives $\chi(L)=-1$ and $\chi(L^{-1})=0$. Thus $L$ has just one cohomology group of dimension one, in degree one, and $L^{-1}$ is acyclic.

On $X=T^m$ take $A_X=\sum_i\operatorname{pr}_i^* A$ and set $L_I=\bigotimes_{i\in I}\operatorname{pr}_i^*L$. Künneth gives
\[
\operatorname{Ext}^k_X(L_I,L_J)=
\begin{cases}
\Omega & I\subseteq J,\ k=|J|-|I|,\\
0 & \text{otherwise}.
\end{cases}
\]
Cut successively by smooth connected divisors of sufficiently large degrees in the indicated ample class to reach a smooth projective surface $S$. Denote the restricted class by $C=A_X|_S$, and continue to write $L_I$ for restrictions. At every cut $Y\subset Z$ down to and including the surface, the groups $H^j(Z,L_I^\vee\otimes L_J(-Y))$ vanish for $j\le2$, by Serre duality and Serre vanishing since $\dim Z\ge3$. Choose the degrees in succession for this finite list and apply Bertini. We use duality, Serre vanishing and the basic intersection and cohomology formulas for surfaces as in \cite[Chapters III and V]{Hartshorne}. Thus restriction preserves Hom and $\operatorname{Ext}^1$ and injects $\operatorname{Ext}^2$. One further large degree $b$ with $bC$ very ample can be fixed so that restriction from $S$ to any smooth connected $\Gamma\in|bC|$ preserves Hom and injects $\operatorname{Ext}^1$ for these pairs, using the same argument with $j\le1$.

Put $B_i=c_1(L_{\{i\}})|_S$. On $S$ we have $B_i\cdot C=0$ and $B_i\cdot B_j=0$ for $i\ne j$, while $B_i^2=-\lambda$ for a common positive integer $\lambda$. Indeed the surface class on $X$ is a positive multiple of $A_X^{2m-2}$, so a mixed pairing includes the factor $A\cdot c_1(L)=0$, and the diagonal includes $c_1(L)^2=-3$ with a common positive coefficient. Choose a fixed ample integral class
\[
D=t'C-\sum_i u_i B_i
\]
by taking $t'$ large. For any positive integer $M$, the polarization $H=MC+D$ then satisfies
\[
\deg_H L_I=\lambda(\theta_I-\theta_*).
\]
Indeed $B_i\cdot D=\lambda u_i$ and $B_i\cdot C=0$. The constant shift is common to all factors. The freedom in $M$ will permit a single stability estimate independent of the ranks.

\subsection{From diagrams to vector bundles}

Write $\mathcal B$ for the Boolean lattice of subsets of $\{1,\ldots,m\}$, with arrows adding a single element and all squares commuting. Use its incidence algebra $\Lambda$ with basis $e_{IJ}$ for $I\subseteq J$, multiplying $e_{IJ}e_{JK}=e_{IK}$ and setting noncomposable products to zero. A diagram is a right $\Lambda$-module $V$, with $V_I=V e_{II}$. Denote the simple supported at $I$ by $D_I$.

Choose a nonsplit extension on $T$
\[
0\longrightarrow L\overset{\iota}{\longrightarrow} Q\longrightarrow\mathcal O_T\longrightarrow0.
\]
On $X=T^m$ let $Q_I$ be the external product with $L$ in the factors indexed by $I$ and $Q$ in the others. On $\mathcal P_X=\bigoplus_I Q_I$ let $e_{IJ}$ act from $Q_J$ to $Q_I$ by $\iota$ in the changed coordinates and the identity elsewhere, acting as zero on the remaining summands. This makes $\mathcal P_X$ a left $\Lambda$-bundle. Define
\[
\Phi_X(V)=V\otimes_{\Lambda}\mathcal P_X,\qquad
\mathcal P=\mathcal P_X|_S,\qquad \Phi(V)=V\otimes_{\Lambda}\mathcal P.
\]
These functors are exact. Indeed, for a single factor the left module is the inclusion $L\hookrightarrow Q$. Locally on $T$ it splits as the sum of the identity arrow on a free rank-one module and the inclusion of zero into a free rank-one module. These are the two indecomposable projectives extended from the ground field. External products of the projectives give projectives for the tensor product algebra $\Lambda$. The same local descriptions hold on restriction to $S$. In particular, the construction takes families of diagrams with locally free vertex spaces to families of bundles and commutes with arbitrary base change. It sends $e_{II}\Lambda$ to $Q_I$ and $D_I$ to $L_I$ on $X$, and likewise on $S$ after restriction. For the latter assertion use $Q/L=\mathcal O_T$ on each coordinate outside $I$. The nonsplit two-vertex diagram on an edge $I\to I\cup\{j\}$ gives the displayed extension in factor $j$ tensored with the unchanged line bundles. Its class is nonzero on $X$ by Künneth and remains nonzero on $S$ by the choice of cuts. For arbitrary vertex spaces the class is this generator tensored with the arrow matrix, by reducing the matrix to identity and zero blocks in suitable bases.

The cohomology of $L$ and $L^{-1}$ and the nonzero connecting map $\operatorname{Hom}(L,L)\to\operatorname{Ext}^1(\mathcal O_T,L)$ give
\[
\operatorname{Hom}_X(Q_I,L_J)=
\begin{cases}
\Omega & I=J,\\
0 & I\ne J,
\end{cases}
\qquad
\operatorname{Ext}^k_X(Q_I,L_J)=0\quad(k>0).
\]
Indeed, on one factor $\operatorname{Hom}(Q,\mathcal O_T)$ and $\operatorname{Hom}(L,L)$ are one-dimensional. All other Ext groups, including the other Hom groups for these sources and targets, vanish. Künneth gives the formula. The assertions in degrees zero and one hold on $S$ too. For the negative-twist vanishings in the cuts, $Q_I^\vee\otimes L_J$ has a filtration with factors $L_K^\vee\otimes L_J$, so the same finite list of vanishings suffices.

Consequently, for every finite-dimensional diagram the following adjunction map is an isomorphism and the displayed extension group vanishes
\[
V\overset{\sim}{\longrightarrow}\operatorname{Hom}_S(\mathcal P,\Phi(V)),
\qquad
\operatorname{Ext}^1_S(\mathcal P,\Phi(V))=0.
\]
Here the map sends $v$ to $u\mapsto v\otimes u$, and the right action on the Hom space is by precomposition. For $D_I$ its nonzero component is the natural quotient $Q_I|_S\to L_I|_S$. The general statement follows by induction on a composition series using exactness and the long exact sequence. In particular $\Phi$ is fully faithful by adjunction.

\subsection{The surface over the arithmetic base}

Sections 6 and 7 first describe the geometric fibres. The choices below are made once for the fixed Boolean lattice and weights. Use the blowup at the three coordinate points over $\mathbb Q$ and take smooth cuts over $\mathbb Q$ by density. The extension defining $Q$ can be chosen rationally by cohomology under field extension. The complex surface is simply connected since the blowup and its products are simply connected and the homotopy Lefschetz hyperplane theorem \cite{Milnor} preserves the fundamental group at every cut down to dimension two.

Spread the product, cuts, extension and polarizations over $\mathbb Z[1/N_0]$. Smoothness of all fibres of all cuts, very ampleness of the required multiples, ampleness of $D$ and nonvanishing of the extension class persist after excluding finitely many primes by openness, properness and cohomology and base change. More explicitly the extension line is locally free after shrinking and the chosen generic class is a basis after shrinking further. Include the finite lists of negative-twist vanishings of Section 6 by upper semicontinuity, including those on the surface for the chosen $b$. The restriction isomorphism on constants ensures geometric connectedness. The intersection numbers are unchanged by the product computation. Thus the same integer $M$ works throughout. General curves for Section 7 are only needed over algebraically closed fields. Increase the bound in the primorial defining $N_0$ to include all the excluded primes and five.

This choice precedes the input to Theorem 1. There is no circular dependence since the relations in Sections 3--5 and the number of operators to be supplied there are fixed. The functor $\Phi$ is defined over $A$ by the same extension and locally projective tensor construction. In particular it sends each family of diagrams to bundles compatibly with base change.

\subsection{The inverse on mixed-characteristic deformations}

Let $D'$ be a local Artin $A$-algebra with residue field $\kappa$, and put $S'=S\times_U\operatorname{Spec}D'$. The adjunction and vanishing on the fibre over $\kappa$ hold by extension to an algebraic closure and faithful flatness. For a flat deformation $\mathcal E$ over $S'$ of a bundle $\Phi(V)$ on that fibre put
\[
N=\operatorname{Hom}_{S'}(\mathcal P_{D'},\mathcal E).
\]
This is a right module over the incidence algebra with coefficients in $D'$, free as a $D'$-module, with reduction $V$. To see this, induct on length. For a small extension $D'\to D''$ with kernel $J$ annihilated by the maximal ideal, flatness gives kernel $J\otimes_\kappa\Phi(V)$ in the restriction to $D''$. Applying Hom from $\mathcal P_{D'}$ gives an exact sequence
\[
0\longrightarrow J\otimes_\kappa V\longrightarrow N\longrightarrow N''\longrightarrow0
\]
by the vanishing of $H^1(S_\kappa,\mathcal P_\kappa^\vee\otimes\Phi(V))$ on the fibre. The left map sends $j\otimes v$ to $j$ times any lift of $v$. Lifts of a basis generate by induction and the sequence. Equality of lengths makes them a free basis, and reduction recovers $N''$. The evaluation
\[
N\otimes_{\Lambda_{D'}}\mathcal P_{D'}\longrightarrow\mathcal E
\]
is an isomorphism on the residue fibre, hence surjective with zero kernel by Nakayama and flatness of the target. Conversely for any deformation of $V$ with free vertex modules, the unit of adjunction into Hom from $\mathcal P_{D'}$ after applying $\Phi$ is an isomorphism between free modules by reduction and the preceding argument. The functors are thus inverse on these families and their morphisms. This also gives compatibility with base change by evaluation and the unit. No coefficient field in $D'$ was assumed.

\section{Uniform slope stability in all dimensions of the diagram}

We use the exact realization $\Phi$ of Boolean diagrams by bundles on $S$. The features needed here are that the simple at $I$ goes to $L_I$, and for an arrow $I\to J$ the corresponding two-vertex representation gives an extension of $L_I\otimes V_I$ by $L_J\otimes V_J$ with class a fixed nonzero element of $\operatorname{Ext}^1(L_I,L_J)$ tensored with $f_{IJ}$.

Suppose the diagrams satisfy $\sum_I\theta_I\dim V_I=1$ and, for all collections of subspaces $W_I\subseteq V_I$ with at least one proper inclusion,
\[
\sum_I\theta_I\dim W_I \le
B\sum_{I\to J}\dim\big((f_{IJ}(W_I)+W_J)/W_J\big)
\]
for one fixed $B\ge0$. We prove that all the realized bundles are slope-stable for a common $M$.

\subsection{Filtrations and degree losses}

Let $F\subset\Phi(V)$ be a coherent subsheaf of strictly positive rank less than that of $\Phi(V)$. Choose any order of the vertices with larger subsets listed first whenever comparable. Each initial segment is upward closed and determines a subdiagram with the full spaces there and zero elsewhere. Its image under $\Phi$ is a subbundle with bundle quotient. This gives a filtration whose successive terms in the associated graded are $L_I\otimes V_I$. Intersect $F$ with the filtration. Its successive quotients are of the form $L_I\otimes U_I$, with $U_I$ a torsion-free subsheaf of the trivial bundle with fibre $V_I$. Set $r_I=\operatorname{rk} U_I$. The divisor class $-c_1(U_I)$ is effective or zero, by taking a nonzero coordinate of the determinant inclusion off a finite set and extending across that set on the smooth surface. In particular
\[
d_I=-bC\cdot c_1(U_I)\ge0,\qquad
d=\sum_I d_I=-bC\cdot c_1(F).
\]
The total $d$ is independent of the order. The formula for the degrees and the ampleness of $D$ give
\[
\deg_H F+\lambda\theta_*\operatorname{rk}F
\le \lambda\sum_I\theta_I r_I-\frac M b\,d.
\]
Restrict to a general smooth $\Gamma\in|bC|$. This may depend on $F$, but $b$ was fixed beforehand. The filtration intersections and all the induced injections restrict correctly for every order at once. Indeed there are finitely many relevant exact sequences, and one avoids the associated points of all their cokernels when choosing the defining section, so that multiplication by the section on each cokernel is injective. One also avoids the finite sets where torsion-free sheaves in these sequences fail to be locally free. In particular each restricted $U_I$ has degree $-d_I$. Below we suppress the restriction symbol.

For a rank-$r$ subsheaf $U\subset V\otimes\mathcal O_\Gamma$ of degree $-e$, the space of constant sections in $U$ has dimension at least $r-e$. The smallest constant space containing $U$ has dimension at most $r+e$. To see this, saturate $U$ to a subbundle of degree $-e'$ with $0\le e'\le e$. Its dual and its quotient in the trivial bundle are globally generated of degree $e'$. For a globally generated bundle of rank $h$ and degree $e'$ on a smooth connected curve, $h^0\le h+e'$ by choosing $h$ generically independent sections and taking the torsion cokernel. Applying this to the dual bounds the dimension of the constant span, which is the rank of the restriction map on constant linear forms. Applying it to the quotient gives at least $r-e'$ constant sections of the saturation. At most $e-e'$ are lost on passing back to $U$.

\subsection{The cost of changing order}

Fix one reference order. For each order take the subspaces $W_I\subseteq V_I$ obtained by evaluating the corresponding $U_I$ at a common general geometric point of $\Gamma$, so $\dim W_I=r_I$. We compare the subspaces on swapping adjacent incomparable vertices $I,J$. In the quotient by the filtration portion preceding this pair the two-step piece is the direct sum $L_I\otimes V_I\oplus L_J\otimes V_J$, since the diagram on this pair is a direct sum. Inside it the induced sheaf from $F$ is the same for both orders. The two possible subsheaves at $I$ after untwisting are the intersection $U_I^-$ with that summand and the projection $U_I^+$ onto it. Thus $U_I^-\subseteq U_I^+$, and likewise for $J$.

Projection and choice of a lift give the canonical map
\[
L_I\otimes U_I^+ \longrightarrow
L_J\otimes((V_J\otimes\mathcal O_\Gamma)/U_J^-)
\]
with kernel $L_I\otimes U_I^-$. Write $d_I^+,d_J^-$ for the losses in the order giving these two terms. Take the constant sections in $U_I^+$ and project the target modulo the constant span of $U_J^-$. The resulting map is zero by the Hom vanishing between the distinct lines on $\Gamma$. Thus the generic rank of the displayed map is at most $d_I^++d_J^-\le d$. Indeed the constant source has codimension at most $d_I^+$ in the generic fibre, and the target discarded in the projection has generic rank at most $d_J^-$. Interchanging the letters yields the same bound for the change at $J$. The fibres at the general point therefore change by nested inclusions of codimension at most $d$.

Any arrow $I\to J$ can be made consecutive, with $J$ first, in some order. For instance list all strict supersets of $I$ other than $J$ first in an admissible order, then $J,I$, then the rest. Any two orders are connected by at most $N^2$ adjacent incomparable swaps for $N=2^m$, by moving successively the next desired vertex to the front of the remaining list.

\subsection{The contribution of an arrow}

In the consecutive order just chosen, the two-step piece on $\Gamma$ is the extension for $f_{IJ}$ with nonzero scalar class, by injectivity of restriction on $\operatorname{Ext}^1$. The subsheaf induced by $F$ projects onto $L_I\otimes U_I$ with kernel $L_J\otimes U_J$. Let $P_I\subseteq W_I$ be the constants in $U_I$ and $R_J\supseteq W_J$ the constant span of $U_J$. Pull the extension back to $L_I\otimes P_I$ and push it out modulo $L_J\otimes R_J$. The subsheaf just described gives a splitting, since its local lifts agree modulo the kernel. The resulting class is the same nonzero scalar class tensored with the map $P_I\to V_J/R_J$ induced by $f_{IJ}$. Hence $f_{IJ}(P_I)\subseteq R_J$ and
\[
\dim\big((f_{IJ}(W_I)+W_J)/W_J\big)\le d_I+d_J\le d.
\]
A swap alters this dimension by at most $2d$, since the source and target subspaces each change by a nested inclusion of codimension at most $d$. Consequently in the one reference order every arrow contributes at most $(1+2N^2)d$. With $a$ arrows in the full lattice, the assumed inequality now gives $\sum_I\theta_I r_I\le Ba(1+2N^2)d$ for this order. At least one $W_I$ is proper by the smaller rank of $F$.

Choose $M>b\lambda Ba(1+2N^2)$. Then $\deg_H F+\lambda\theta_*\operatorname{rk}F\le0$ by the degree estimate. In comparison $\deg_H\Phi(V)+\lambda\theta_*\operatorname{rk}\Phi(V)=\lambda>0$. This proves strict slope stability for every diagram in the family, with the same surface and polarization throughout.

\subsection{A quantitative form of the equality case}

The argument proves a little more than stability. Write
$\partial F=\deg_H F+\lambda\theta_*\rk F$ and let
\[
         \eta=\frac{M}{b}-\lambda Ba(1+2N^2)>0 .
\]
For every nonzero subsheaf of smaller rank we obtained
\[
                  \partial F\le -\eta d .
\]
Consequently each integer $D\ge0$ such that $\partial F\ge-D$
bounds the total loss $d$ by $\lfloor D/\eta\rfloor$.
The defect at every arrow in the reference order is at most
$(1+2N^2)\lfloor D/\eta\rfloor$. In particular, given a
preassigned $D$ we could enlarge $M$ once to force $d=0$ in that
entire range for \emph{all} the diagrams at once.

This force on the graded pieces does not yet classify the sheaf.
Already a bundle kernel with a single length-one point removed
has unchanged rank and degree. More precisely, given a nonzero
bundle kernel $K$ over an algebraically closed field and a point
$x$, choose a nonzero linear functional on $K(x)$ and let
$K'$ be the kernel of $K\to k(x)$. Then $c_1(K')=c_1(K)$ and
\[
                   P_{G_0/K'}(z)=P_{G_0/K}(z)+1 .
\]
Thus controlling the constant term of the Hilbert polynomial
will be necessary when proving that there are no additional
quotients. Section 9 handles this after the comparison of
deformations.

\section{From deformations to full arithmetic components}

Each of $B,X,Y$ carries an actual family of diagrams with one dimension vector. Distinct geometric points in a fibre give nonisomorphic diagrams. By Sections 2--5 the family identifies local Artin deformations of a point over $U$ with isomorphism classes of deformations of its diagram. Applying $\Phi$ gives slope-stable bundles with the same deformation property by Sections 6--7. Their Hilbert polynomial is fixed by the dimension vector since the classes on fibres are sums of classes of the relatively defined lines with their indicated multiplicities, and each line has constant Hilbert polynomial over the connected base. These families give morphisms to the corresponding projective moduli schemes of Gieseker-semistable sheaves. They land in the stable open loci by slope stability and are injective on geometric points by full faithfulness.

We use Langer, Theorem 0.2 and the discussion following it~\cite{Langer}. The base ring is Nagata, the morphism projective with geometrically connected fibres, and $H$ relatively ample. One may take a very ample multiple without changing stability. On the stable locus the framed Quot presentation is a principal projective linear group bundle in the flat topology. We only need this stable presentation under base change.

Here are details for the local rings. The base is Jacobson with finite residue fields at closed points. All schemes here are of finite type over this base. For a closed point of a source and its image the finite residue extension is trivial by geometric injectivity and perfectness of finite fields. On a local Artin test with the same residue field, the torsor for the framed presentation admits a section. On the residue field the given bundle with a frame of sections of a sufficiently positive twist supplies a section, and the torsor is smooth so the section lifts. Two lifts differ by a projective change of frame, lifting to a linear one since the test ring is local. Conversely every flat deformation admits a frame for this twist by vanishing and base change. Flat deformations of a bundle remain locally free by lifting bases and using flatness to kill the kernel. The choice of identification on the residue fibre causes no ambiguity for isomorphism classes since the automorphisms are scalars and lift. Thus maps into the stable moduli scheme centered at the given point classify exactly these deformations.

Consequently the maps on completed local rings are isomorphisms, by testing all local Artin $A$-algebras with the given residue identification. For clarity, each morphism is proper by projectivity of the source over $U$ and separatedness of the target. It is quasi-finite by geometric injectivity, hence finite. At each closed image point the completion of the finite direct image algebra is the completed local ring of the unique point above it. Thus the map from the target structure sheaf to this algebra is an isomorphism near each such point by faithful flatness of completion and coherence. These neighbourhoods cover the closed image, since its nonempty closed subsets have closed points. Finiteness then shows that the morphism is an open and closed immersion.

The same comparison shows that $G_0=\Phi(M_0)$ is slope-stable and rigid on every geometric fibre. Indeed the kernel of the identity quotient has rank zero, so no first-order deformation remains after fixing the frame.

\section{The equality case and the entire Quot scheme}

Use $G_0=\Phi(M_0)$, denoting also by $M_K$ its diagram after Sections 4 and 5. For $\dim K=t$ the bundle $\Phi(M_K)$ has a Hilbert polynomial $P_t$ depending only on $t$. Indeed the dimension vector is a fixed vector minus $t$ times a fixed nonnegative vector $\rho$. Before the diagram construction only the dimension of $Z'$ changes. Each new vertex is a copy, a direct sum or zero. Some copy of $Z'$ remains, so $w=\sum_I\rho_I>0$. The class of the bundle is the sum of the classes of the lines with their respective multiplicities. Define $P_t$ by this sum of Hilbert polynomials even for ranks with no invariant subspace. Each vector of multiplicities is nonnegative for $0\le t\le d$ since $N>d$. Take $P_B,P_X,P_Y$ to be $P_{a_0},P_{a_1},P_{a_2}$, respectively. The natural quotient from $G_0$ has kernel of rank $wt$ and weighted degree zero, where we write
\[
\partial F=\deg_H F+\lambda\theta_*\operatorname{rk} F .
\]
Indeed $\partial G_0=\partial\Phi(M_K)=\lambda$. Every subsheaf of intermediate rank has $\partial F\le0$ by Section 7. This proves maximal degree and gives the slope formula $-\lambda\theta_*+\lambda/\operatorname{rk}$ for all four bundles. As $N$ increases the coordinate vertex $W$ alone forces their ranks to infinity. The fixed surface and all constants of Section 7 are unchanged.

We show that these are \textbf{all} quotients of polynomial $P_t$ for $t=a_0,a_1,a_2$. Work first at a geometric point and let $F\subset G_0$ be the kernel of any such quotient. Rank and $H$-degree are determined by the two highest coefficients of the Hilbert polynomial by Riemann--Roch on a smooth surface. Thus $\operatorname{rk}F=wt$ and $\partial F=0$. The strict choice of $M$ in Section 7 forces the total loss $d$ of that section to vanish. Each graded subsheaf $U_I\subset V_I\otimes\mathcal O_S$ is therefore a constant subspace $W_I$ off a finite set. In detail, the nonzero coordinate of the determinant inclusion has an effective zero divisor of $C$-degree zero, hence no zeros. It trivializes the determinant. All Plücker coordinates are then constant regular functions, and the inclusion has full rank wherever $U_I$ is locally free. This proves the assertion, with the zero rank case automatic.

The subspaces $W_I$ form a subdiagram by the arrow estimate at $d=0$ and their weighted sum is zero by the degree formula. The equality analysis of Section 5 identifies this subdiagram with the kernel diagram of $M_0\to M_K$ for an invariant subspace $K$. Comparing ranks gives $\dim K=t$.

There is no freedom to move the filtration inside $G_0$. In fact the composite
\[
F\longrightarrow G_0\longrightarrow\Phi(M_K)
\]
is filtered with zero associated graded, by the definition of the $W_I$ and exactness on diagrams. Induct on the filtration steps of $F$. If the preceding step maps to zero, the next graded piece maps to the preceding portion of the target filtration. Such a map vanishes since its source is a sum of copies of $L_I$ off a finite set, whereas every earlier target factor is a sum of copies of a different $L_J$. A map between these lines off finitely many points extends by normality and is zero by Section 6. The target is torsion-free, so vanishing on that open suffices. This proves the induction. Thus $F$ lies in the indicated bundle kernel. Their Hilbert polynomials agree. A nonzero coherent cokernel would have positive Hilbert polynomial for large twists, so they coincide. In particular no torsion quotient or point modification was discarded.

\subsection{Deformations and flags}

Each of $B,X,Y$ maps to its Quot scheme by the universal family, bijectively on geometric points by the preceding argument and the uniqueness of $K$. Over a local Artin base any deformation of a quotient has target a deformation of the target bundle. By Sections 3--6 it is isomorphic to the bundle from a unique deformed invariant space. The map from $G_0$ is a scalar times the canonical quotient, since its source corresponds to $M_0$. The scalar must be a unit by reduction and is absorbed by an automorphism of the target. Conversely every such invariant space gives that quotient. This is a natural identification on local Artin tests. The finite morphism and completion argument of Section 8 now gives isomorphisms onto the entire Quot schemes. As there, the residue fields at closed points agree since they are finite and the geometric fibres contain only one point.

Over the product the flag condition is the vanishing of the map from the first kernel to the second quotient. On local Artin tests it says precisely that a map of the two targets compatible with the maps from $G_0$ exists. By Section 3 this is the scalar $1$ condition, or $K\subset L$. Thus each flag subscheme equals the corresponding incidence from Section 2. Here equality on all local Artin tests at closed points suffices for equality of closed subschemes, by testing the successive maximal-ideal thickenings inside each subscheme and using the Krull intersection theorem.

\subsection{The determinantal scheme}

On the product for any two of the three moduli loci, in order, take the universal bundles supplied by the two quotients. Locally the derived direct image of $E^\vee\otimes F$ from the product with $S$ is represented by a complex of finite free modules starting in degree zero, compatible with derived base change. This is the standard cohomology and base change complex for a projective flat family and a vector bundle. Equivalently use perfection for smooth proper projection and split off any negative terms locally by fibrewise vanishing. The determinantal locus uses the maximal minors of the first differential, of size the rank of its source, and is unchanged by invertible row and column operations or adjoining contractible summands. Trivializing any parameter line twists gives the same ideals.

At a geometric point the kernel has dimension zero or one by the scalar formula. In the former case the ideal is the unit ideal. In the latter case an invertible minor splits off an identity block leaving a single column, possibly with zero rows. The determinantal ideal is generated by the remaining entries. On a local Artin test these entries vanish exactly when the kernel contains a vector nonzero modulo the maximal ideal. By base change this means that some morphism of bundles reduces to a nonzero map. Under full faithfulness and Section 3 its scalar must be a unit, so the condition is exactly $K\subset L$. Therefore this determinantal scheme, with all its nilpotents, is again the prescribed incidence. In particular one must distinguish a map with nonzero reduction from a nonzero map killed by the maximal ideal.

\subsection{Relative flags}

Consequently the entire two-step flags recover the three inclusions of Section 2. In a chain of three quotients the intermediate maps are unique because the maps from $G_0$ are surjective. Thus the whole three-step flag is the fibre product of the two consecutive flags over the middle Quot scheme. This gives $R$ with its specified map to $B$.

On any test scheme over $B$ a quotient of the pulled-back universal bundle $\mathcal G$ is exactly the second step of a flag starting at $G_0$ with prescribed first step. The corresponding statement holds for longer flags. This proves the relative assertions, without assuming any flatness of $X,Y,R$ over $B$. The determinantal complexes and their minors commute with base change as well. The relative product over $B$ is closed in the absolute product and already contains $R$ scheme-theoretically. For the degree assertion, if a source bundle has $\partial=\lambda$ then any quotient target in the construction also has $\partial=\lambda$. Its kernel has $\partial=0$, maximal by Section 7 applied to the source. This includes quotients of the intermediate sources and proves Theorem 1. $\square$

\section{A smooth projective family for the integer test}
\label{sec:encoding}
Use the elliptic curve $E$ of Section 1, with affine equation
$y^2=x^3+x^2+2x$. Besides its origin $O$ we use
\[
              Q=(0,0),\qquad R=(1,2).
\]
Inversion changes the sign of $y$, so $Q$ has order two and
$R$ is outside the two-torsion. Let $B=E\times\PP^1_s$,
$C=\PP^1_e$ and $L=C\times B$. We construct a projective
morphism $q:Y\to L$ with $Y$ smooth over all of $C$. The second
factor of $B$ produces a regular local ring of dimension two at
a potential failure of extension. The elliptic factor supplies
a discrete collection of derivatives.

\subsection{An affine chart in a smooth closed family}
\label{sec:chart}

By the Davis--Putnam--Robinson--Matiyasevich theorem
\cite{DPR,Mat,MRDP} take an integer polynomial $f$ for which
\[
 D=\{n\in\ZZ:\exists m\in\ZZ^l,\ f(n,m)=0\}.
\]
One can encode signs, express nonnegativity by four squares, and
combine simultaneous equalities by a sum of squares in the integer
variables. We can require $l\ge1$ by adding a variable constrained to
be zero. We count witnesses for this presentation individually.
No finiteness conjecture for Diophantine representations is needed.

A projective closure of $f=0$ might be singular. Even after making
the affine centre smooth, resolution could interfere with the fibres
at exceptional parameters. We arrange that the projective centre is
an explicit product over $C$. Its intersection with the hyperplane
at infinity may be singular. We never have to blow up that
intersection.

Use coordinates $[e_0:e_1]$ on $C$ and $[m_0:\cdots:m_l]$
on $\PP^l$. On the finite charts write $e=e_1/e_0$ and reuse
$m_j$ for $m_j/m_0$. Put
\[
                         F(e,m)=1+f(e,m)^2.
\]
Choose $a,b$ strictly larger than the degrees of $F$ in $e$ and
in the block $m$, respectively. Bihomogenize
\[
                  F,\quad eF,\quad m_1F,\ldots,m_lF
\]
to the same bidegree $(a,b)$. Include all monomials of this
bidegree as well. Denote the resulting sections by $s_0,\ldots,s_r$,
with $s_0$ the homogenization of $F$. The monomial block gives
the Segre--Veronese embedding. Adding linear combinations of these
sections composes it with a linear closed immersion. Let
$\iota:C\times\PP^l\to\PP^r$ be this embedding and take
$W\subset C\times\PP^r$ to be the image of
$(\operatorname{pr}_C,\iota)$. It is smooth over $C$ with every
fibre a projective space.

\begin{lemma}[Integer directions]\label{lem:intdir}
In the chart with first coordinate nonzero, points of $W_e$ having
all coordinates in $\ZZ$ correspond bijectively to integer witnesses
at $e$. This holds in every characteristic-zero field. The zero
tuple never occurs even for geometric points.
\end{lemma}
\begin{proof}
The section $s_0$ vanishes on $e_0m_0=0$ by the strict degree
bounds. In particular the fibre at infinity misses this chart.
When $1+f^2=0$ over the algebraic closure the point also misses
the chart, but the monomial block still defines the embedding.
In the chart the coordinates $x_j=s_j/s_0$ are
\[
 \left(e,m_1,\ldots,m_l,
       \left(\frac{e^i m^\alpha}{F(e,m)}\right)_{
                0\le i\le a,\ |\alpha|\le b}\right).
\]
Thus $e,m$ must be integers and $1/F(e,m)$ must also be an integer.
In the prime subfield $F(e,m)$ is a positive integer, forcing
$F(e,m)=1$. Conversely for $f(n,m)=0$ the displayed tuple is
integral at $(n,m)$. The constant monomial gives $1/F$, which
is nonzero everywhere in the chart.
\end{proof}

As an equation of schemes, $x_1-e$ vanishes on the part of $W$
in this chart. This linear relation will eliminate first-order
variations of the parameter, even at a multiple root of $f$.

\subsection{Relative blowups and the obstruction to extension}

Each centre below is smooth over $C$ inside an ambient scheme
smooth over $C$. Relative coordinates can be chosen \'etale
locally so that the centre is a coordinate subspace. Indeed,
lift relative coordinates on the centre and complete their
differentials by differentials of local generators of its ideal.
The conormal sequence and smoothness give the required basis on
the fibres. Apply the relative Jacobian criterion and Nakayama's
lemma. The blowup in $(u_1,\ldots,u_h)$ has charts using the
coordinates $u_i$ and $u_j/u_i$ for $j\ne i$ in place of those
generators. It is smooth over $C$, with fibres equal to the
corresponding blowups, by these charts. For a smooth relative
divisor containing the centre we may choose $u_1$ to cut out the
divisor. Its strict transform misses the $u_1$-chart and in the
other charts is given by $u_1/u_i=0$. It is itself smooth over $C$.

\begin{lemma}\label{lem:lift}
Suppose a map from an integral scheme $T$ to a scheme with blowup
centre $Z$ lands outside $Z$ on a dense open. It lifts exactly
when the image ideal of the inverse image of the ideal of $Z$
is invertible. The lift is then unique. In particular the ideal
of two regular parameters at a smooth surface point prevents a lift.
\end{lemma}
\begin{proof}
For sufficiency apply the universal property of the blowup
\cite[Tag 0806]{Stacks}. Conversely the extended ideal on the
blowup is invertible. Its image ideal on $T$ is locally principal,
with nonzerodivisor generator by integrality and the generic
assumption. Uniqueness also follows by separatedness. The maximal
ideal at a smooth surface point cannot be principal by the
dimension of its cotangent space.
\end{proof}

\subsection{Two separate tests on the elliptic curve}

Use $V=E^r$ for the possible values and $p$ for the domain variable
in $E$. In $Z_0=C\times E\times V$ blow up the disjoint union
\[
 C\times\{Q\}\times\{O^r\}
       \quad\amalg\quad
 C\times\{O\}\times V[2],
 \qquad V[2]=\ker([2]:V\to V).
\]
Let $Z_1$ denote the result. The second centre is finite \'etale
over $C$ and can be treated one point at a time after geometric
base change. Let $A$ now denote the strict transform of the divisor
$p=Q$ and $D_0$ the exceptional divisor over $p=O$.

Choose a uniformizer at $O$ on $E$ defined over $\QQ$. Translation
in the group supplies the same tangent coordinates in the output
at every point of the second centre. Hence
\[
                  D_0=C\times V[2]\times\PP^r .
\]
In the chart where the domain direction is nonzero we have the
coordinates $x_j=z_j/t$, with $t$ the domain parameter and $z_j$
the translated output parameters. The description is defined over
$\QQ$ by translation over $V[2]$ itself.

Pull $W$ back along $D_0\to C\times\PP^r$. Blow up this closed
centre in $Z_1$ to obtain $Z_2$. The strict transform $D'$ of
$D_0$ is smooth over $C$ by the relative charts above. The divisor
$A$ stays unchanged since it lies over $Q$. Finally put
\[
 Y=\operatorname{Bl}_{(D'\times\{0\})\amalg(A\times\{\infty\})}
              (Z_2\times\PP^1_s).
\]
All these maps are projective. Composing the blowdowns with
projection away from $V$ gives $q$. Each step has smooth total
space over $C$.

The point $Q$ will fix a translation, while $O$ will impose a
derivative condition. Separating these two places lets us modify
only the divisor containing the entire smooth copy of $W$.
No transversality of $W$ to a hyperplane at infinity is required.

\subsection{Classification of the sections}
\label{sec:classification}

Fix $e\in C(k)$ with $k$ a characteristic-zero field. Composing
a section over $B_k$ with the blowdowns gives a morphism to
$V_k$. Every morphism from a projective line to an elliptic
curve is constant by Riemann--Hurwitz. Thus this morphism has
the form $g\circ\operatorname{pr}_E$, for a morphism
$g:E_k\to V_k$. Restrict at $s=0$ to define $g$, then use equality
on geometric points of the reduced domain. Since the blowdowns
are isomorphisms away from $O,Q$, there is at most one section
over a given $g$ by separatedness.

First work over $Q$. If $g(Q)\ne O^r$ then the first two
blowups are isomorphisms near the graph at this point. A local
parameter $t_Q$ on the domain cuts out $A$ there. The inverse
image of the last ideal at $(Q,\infty)$ is
\[
                         (t_Q,1/s),
\]
contradicting Lemma~\ref{lem:lift}. If $g(Q)=O^r$, the pulled-back
ideal in the first blowup is $(t_Q)$, since the domain parameter
is itself a generator and all output parameters vanish there.
The graph lifts to the $t_Q$-chart, missing $A$ altogether.

A pointed morphism of elliptic curves is a homomorphism
\cite[Chapter III]{Silverman} after identifying the origins.
The $j$-invariant is
\[
 j(E)=256\,\frac{(1^2-3\cdot2)^3}{2^2(1^2-4\cdot2)}
      =\frac{8000}{7}.
\]
This is not an algebraic integer. The integrality theorem for
singular moduli \cite{CM} excludes complex multiplication. Thus
$\End(E_{\CC})=\ZZ$. For any characteristic-zero field we can
descend a given map to a finitely generated subfield, embed that
subfield in $\CC$ and descend equality with integer multiplication
by faithful flatness. Hence every map passing the first test has
\[
                g_j(p)=[n_j](p-Q),\qquad n_j\in\ZZ .
\]
This proves in particular that $g(O)$ belongs to $V[2]$.

Now work over $O$. The graph pulls the first ideal back to
$(t)$ here. Its lift meets $D_0$ on the affine direction chart
at $x=(n_1,\ldots,n_r)$, since translation identifies the
tangent maps and the derivative of $[n]$ is multiplication by
$n$. If $(e,x)$ misses $W$ the next blowup is locally unchanged
at the graph and the final centre pulls back to $(t,s)$ at
$(O,0)$. This is impossible. If $(e,x)$ lies on $W$, the
pullback of the next ideal is $(t)$ as it includes $t$ and
every generator vanishes along $t=0$. The graph lifts to the
$t$-chart disjoint from $D'$. It also misses $A$ by the first
test, so the final blowup has no effect on it.

By Lemma~\ref{lem:intdir} there is exactly one section per
integer tuple $(n,m)$ with $f(n,m)=0$ and $e=n$. All such
sections are defined over $\QQ$. Extension of the ground field
adds none.

\subsection{Two local sections and geometric fibres}

On the complement of $(O,0)$ use $g=0$. It passes the test at
$Q$, and its zero direction misses $W$ at $O$ for every parameter.
Thus the graph lifts over this open uniformly over $C$.
On the complement of $(Q,\infty)$ use the constant map with first
coordinate $R$ and other coordinates $O$. Its value is outside
$V[2]$, so it misses the exceptional divisor over $O$. It meets
$A$ only over $Q$. Again it lifts on the specified open uniformly
over $C$. These two opens cover $B$.

The total space and the fibres $Y_e$ are geometrically integral.
Starting with integral products over an algebraic closure, the
relative charts give successive blowups along proper centres,
which are integral by the Rees algebra construction. The morphism
$q$ has geometrically connected fibres. Each blowup has projective
spaces or points as its geometric fibres and projection away from
$V$ has geometrically connected fibres. A proper surjective map
with connected fibres has connected inverse images of connected
closed sets, by taking the two closed images of a putative
disconnection. Apply this observation successively after extending
to an algebraic closure of each residue field. Over $p\notin\{O,Q\}$
we have the original product with $V$.

\subsection{Why the two maps out of the family differ}

One can identify the failure of flatness of $q$ directly. The
generic fibre of $q$ has dimension $r$. Over $(e,Q,\infty)$ the
exceptional divisor of the final blowup contains a
$\PP^1$-bundle over the strict transform of $V$ blown up at
$O^r$. Its dimension is $r+1$. Over $(e,O,0)$ there is also a
$\PP^1$-bundle over each component of the strict transform
of the first exceptional divisor in $Z_{2,e}$. These components
have dimension $r$. Here we use the projectivized normal bundle
of a smooth codimension-two centre. These fibre dimensions
preclude flatness at points of maximal local fibre dimension,
by the dimension formula for flat local maps. The map to $C$
stays smooth at the same points.

In particular the local sections have a purpose beyond providing
rational points on the generic fibre. They guarantee that each of
these special fibres can be traversed by a section on a genuine
open neighborhood in the base. The obstruction is to the
simultaneous choice of a single algebraic map to $V$ compatible
with both neighborhoods. The proof of Section 19 will exploit
exactly that distinction.

\section{The entire section scheme}

Consider the scheme $\mathcal T$ over $C$ whose points consist of a parameter $e$ and a section over $B$ at that parameter. On a test scheme $T\to C$ these are maps $B\times T\to Y$ over $L$ using the specified parameter. This scheme is locally of finite type over $\mathbb Q$. Indeed it is the usual relative scheme of sections, obtained by the graph construction on the Hilbert schemes of $Y/C$ using the open locus where the projection of the universal subscheme onto $B$ is an isomorphism. One takes all graph polynomials. We now prove
\[
\mathcal T\simeq
\coprod_{\substack{(n,m)\in\mathbb Z^{1+l}\\ f(n,m)=0}}
\operatorname{Spec}\mathbb Q
\]
over $C$, each indicated point mapping to $n$.

It remains to check scheme structure. Work at a section over an algebraically closed field $k$ and deform both it and its parameter over $k[\epsilon]/(\epsilon^2)$. After blowing down, the deformed map to $E^r$ still carries the entire subscheme $\{Q\}\times\mathbf P^1_s$ to the identity, including over the dual numbers. In fact the original section uses the domain-direction chart of the first blowup over this subscheme, so the deformation does as well. In that chart each output parameter is divisible by $t_Q$, hence vanishes on $t_Q=0$.

Two lifts to $E^r$ of the original map differ to first order by a global section of the pulled-back tangent bundle. This is a trivial bundle, and all global regular functions on the smooth connected projective $B_k$ are constant. Since the difference vanishes above $Q$, it is zero. Thus the map to $E^r$ is unchanged. Near $O$ the direction coordinates are unchanged too, since $t$ is a nonzerodivisor even over the dual numbers. On the second blowup the deformation remains in the $t$-chart near $\{O\}\times\mathbf P^1_s$. The equation $x_1-e$ is a multiple of $t$ there. Restriction to $t=0$ forces the parameter deformation to vanish.

Finally the whole section is unchanged off $\{O,Q\}\times\mathbf P^1_s$ because the blowdowns are isomorphisms there. That open is schematically dense even after extension to the dual numbers, as follows again from the nonzerodivisor property. Separatedness gives equality everywhere. The tangent spaces of $\mathcal T$ are zero. Each closed point is rational by the section classification, and in any finite-type affine open every local ring at a closed point is therefore a field by Nakayama. Such an affine open is a finite disjoint union of reduced rational points, proving the displayed formula.

\subsection{The graph condition in families}

Here are details of the open condition used at the start of this
section. On a finite-type Hilbert scheme piece $H$ over $C$ let
$Z$ denote the universal subscheme and
\[
                \rho:Z\longrightarrow B\times H
\]
the projection. It is proper. At a point $h$ of $H$ for which
$\rho_h$ is an isomorphism, remove the image in $H$ of the
non-quasi-finite locus. That locus is closed in $Z$, and its
image is closed because $Z\to H$ is proper. The map $\rho$
has become finite. Consider the map
\[
                \OO_{B\times H}\longrightarrow \rho_*\OO_Z .
\]
Its cokernel vanishes on the fibre by finite base change, and
hence in a neighborhood by Nakayama. Remove the projection of
its support using properness of $B$. Now the map is surjective.
The target is flat over $H$ since $Z$ is flat over $H$ and
$\rho$ is finite, as one checks over affine opens. Thus the
kernel restricts exactly to the kernel on the fibre, which is
zero. Remove its support in the same way. The resulting finite
morphism is an isomorphism. These opens together give the
section functor on all test schemes since being an isomorphism
persists under base change and can be checked after a field
extension on each individual fibre in this argument.

There is a useful consequence concerning infinitesimal
parameters. Let $T$ be a connected nonempty $\QQ$-scheme and
suppose that $e:T\to C$ admits a global section of the pulled-back
problem. Then $e$ is the constant map at an integer in $D$, as
a morphism even when $T$ is nonreduced. Moreover the section
itself comes by pullback from a single integer witness. Indeed a
map to the disjoint union describing $\mathcal T$ factors through
one summand by connectedness. No finiteness or reducedness
assumption on $T$ is needed.

\section{From sections to stable quotients}

Apply the consequence of Theorem 1 to $Y\to L=C\times B$ over $\mathbb Q$. This identifies the whole morphism with the relative Quot projection for one family $\mathcal G$ of stable bundles on $S$, with polynomial $P$ independent of $e$. Both $L$ and $Y$ are geometrically connected, hence their open and closed images are whole connected moduli components. The exact Hom graph and the degree and stability properties follow from the same theorem. The identification of functors holds over arbitrary bases. In particular $\mathcal T$ from Section 11 is the scheme of global quotients of the indicated relative polynomial, with parameter allowed to vary. This proves Theorem A and the geometric claims of Theorem B.

\subsection{Computability and a degree obstruction}

For the one-family assertion enumerate programs on signed integer inputs with repetitions, giving every program arbitrarily large indices $j\ge0$, for instance by appending ignored instructions to its code. Use Theorem A with the single computably enumerable set
\[
D_*=\{2^j(2m+1):m\in\mathbb Z,\ \text{program }j\text{ halts on }m\}.
\]
Each nonzero integer determines $j,m$ uniquely by its two-adic valuation and its signed odd part. Every program index gives a computable injection by this formula.
Every parameter fibre is smooth and geometrically integral.
Choose an index for a complete computably enumerable predicate.
This proves hardness for the fixed family both on all integer inputs
and along the corresponding progression.

The upper bound in computability has a general form. For any fixed projective morphism defined over $\mathbb Q$ as here, the integer parameters admitting a regular section over $\mathbb C$ form a computably enumerable set. Indeed a section over $\mathbb C$ yields a point of some finite-type open in the scheme of sections and hence a point over a number field. Enumerate finite affine covers of the domain by principal opens in its standard charts, choices of target charts, and regular coordinate formulas on those opens over number fields. Test coverage, the equations, the projection identity and agreement on overlaps by polynomial ideal computations, using localization for denominators. These tests are effective by the Nullstellensatz and Gr\"obner bases. Every section over a number field has such a finite description by quasi-compactness, so this procedure eventually finds one when it exists. Together with Theorem A this gives exactly all computably enumerable sets on the integer parameters, even with the stipulated local sections and stable moduli realizations.

Fix the curve $E\times\{1\}$ in $B$ and measure degree there with a fixed very ample line bundle on $Y$. We may take a very ample bundle tensored with the pullbacks of a globally generated positive-degree line bundle on each output copy of $E$ under the blowdown. For this choice the degree of a section is at least
\[
n^2+\sum_{i=1}^l m_i^2+1
\]
since the degree of multiplication by a nonzero integer $a$ is $a^2$ and a constant map contributes zero. A computable upper bound on the minimum successful degree would let us decide membership by testing a bounded finite list of integer witnesses. This is impossible for the chosen $D$, including on the smooth sequence. The same absence of a bound holds for any other fixed ample bundle, since a sufficiently high power of it tensored with the inverse of our chosen bundle is ample.

The obstruction is global regularity on the surface $B$. A quotient exists on each of the two stated open pieces for every parameter. Agreement on their intersection is the global issue. No inequality, exclusion of a boundary or prescribed behaviour at a point is part of the quotient question. $\square$

\section{A second problem over the arithmetic base}
\sectionlead{Theorem 2. An undecidable factorization problem with solutions everywhere locally.} One may fix the smooth parameter schemes
\[
B=\mathbf P^2_U,\qquad X=B\times_U\mathbf P^d_U,\qquad
Y=B\times_U\mathbf P^1_U
\]
for a fixed $d$, one bundle $G_0$ as in Theorem 1 and the resulting universal quotient $\mathcal G$ over $B$. Use the three sections $0,1,\infty$ of the last projective line for three fixed quotient families
\[
\mathcal G\twoheadrightarrow\mathcal F_0,\quad
\mathcal G\twoheadrightarrow\mathcal F_1,\quad
\mathcal G\twoheadrightarrow\mathcal F_\infty .
\]
For an $A$-algebra $D$ and a point $b\in B(D)$ and $i=0,1$, ask whether there is a quotient $\mathcal G_b\twoheadrightarrow E$ of polynomial $P_X$ such that

\begin{enumerate}
\item the specified quotient to $\mathcal F_{i,b}$ factors through $E$,
\item on \textbf{every} geometric fibre of $\operatorname{Spec} D$ one has $\operatorname{Hom}(E,\mathcal F_{\infty,b})=0$.
\end{enumerate}

In particular the second condition excludes new maps after reduction at any prime still present. Over $D=A$ the two questions can encode two independent halting problems even though the required factorizations with avoidance always exist after extension to every nonzero local $A$-algebra. On the inputs below, answers over different localizations can be prescribed simultaneously.

More precisely, let $\Sigma$ be any finite set of primes not inverted in $A$. At each subset $J\subseteq\Sigma$ choose two computably enumerable sets $C_{0,J},C_{1,J}$ of integers, increasing under inclusion of $J$. For $J\not\subseteq\Sigma$ put both sets equal to $\mathbb Z$. There is a computable injection
\[
x\longmapsto b(x)=[1:M:a(x)]\in B(A)
\]
such that over $D_J=A[1/p\mid p\in J]$ the answer for $i$ is yes exactly when $x\in C_{i,J}$. Here $J$ ranges over arbitrary sets of primes not inverted in $A$. The family, surface, ranks, polynomials and all three quotient maps are independent of $\Sigma$ and of the programs. The constant $M$ depends only on $\Sigma$. For $\Sigma=\varnothing$ the input points all lie on a fixed line. In fact the factorization alone always exists over $A$. For every prime $t$ outside $\Sigma$ and the inverted primes it can be chosen with avoidance failing precisely at $t$, with multiplicity one.

\section{Two parameters for arbitrary finite sets of primes}

We construct two \textbf{fixed} finite systems of polynomial equations over $\mathbb Z$ with parameters $M,a$ and the following property. On a computably chosen sequence of integer inputs they have solutions over $D_J$ exactly as prescribed in Theorem 2. We need both directions of this equivalence, including the integrality of the auxiliary unknowns when solutions are constructed.

Let $P_0$ be the primes inverted in $A$ and take
\[
M=\prod_{p\in\Sigma}p .
\]
Encode $\Sigma$, all the programs for the two lists and the integer $x$ in a positive integer $h$ by any effective injective tuple code with decidable range. Choose a positive integer $a$ such that
\[
v_2(a)=h,\qquad -a\text{ is a nonsquare modulo every }p\in\Sigma .
\]
For each such odd prime choose the first suitable nonzero residue, and take the least positive simultaneous solution with $a\equiv 2^h\bmod 2^{h+1}$ by the Chinese remainder theorem. The valuation recovers the full code. In particular this is an injection.

\subsection{A rational test with integral witnesses}

Write $v_p$ for the additive valuation normalized by $v_p(p)=1$. A rational number is integral at $p$ if $v_p\ge0$, including zero by convention.

We will ask whether a positive rational $H$ is represented by a positive definite ternary integral form $F$ over $\mathbb Q$. Use the equations
\[
b=1+\sum_{j=1}^4 u_j^2,\qquad F(L,T,Z)=b^2 H .
\]
Over any subring of $\mathbb Q$ these imply rational representation since $b$ is nonzero. Conversely a rational representation gives \textbf{integer} witnesses $b,u_j,L,T,Z$ by taking a positive common denominator for the representing triple and expressing $b-1$ by four squares. Below $H$ is a polynomial in the tested variable $z$, so these are polynomial equations.

For every odd $p\in P_0$ choose an integer $0<d_p<p$ with $-d_p$ nonsquare modulo $p$. Choose positive $c_p$ divisible by $8d_p$, with valuation one at $p$ and $c_p/p$ nonsquare modulo $p$. Use
\[
F=L^2+d_pT^2+pZ^2,\qquad H=1+c_p z^2 .
\]
Negative $p$-valuation of $z$ gives $H$ odd valuation with nonsquare leading unit. The sum of the first two terms of $F$ always has even valuation when nonzero because the two leading terms cannot cancel. An odd valuation of $F$ thus requires the last term to lead, with square leading unit. This rules out negative valuation of $z$.

For $2\in P_0$ use $F=L^2+T^2+Z^2$, $H=1+7z^4$. If $v_2(z)<0$, division by $z^4$ gives a sum of three rational squares equal to a unit seven modulo eight. No summand can have a denominator divisible by two, since multiplying the three square roots by a minimal power of two clearing such denominators would give a sum divisible by four with at least one odd square. Three integral squares cannot give seven modulo eight.

For these fixed tests rational representation holds whenever $z$ is integral at every prime in $P_0$. Indeed for the odd-prime form the target is a unit square locally at each prime dividing $2d_p p$, by the chosen congruences. All those primes belong to $P_0$ since the inverted primes are an initial segment. At each other prime the form is nondegenerate modulo an odd prime and represents every integral residue by a nonsingular vector. Fix the last coordinate equal to one and intersect two sets of translated or scaled squares, each of size $(p'+1)/2$ over the residue field of order $p'$. Hensel lifting, clearing even powers of denominators if needed, gives all values over the local field. For three squares the same argument covers odd primes. At two the target for even $z$ is one modulo eight and for odd $z$ it is eight modulo sixteen. In the second case divide by four to give two or six modulo eight. Subtract one or respectively one and four, leaving a unit square. All targets are positive at the real place. The Hasse--Minkowski theorem~\cite{Hasse} applied to $F-Hw^2$ gives rational representation because positive definiteness forces $w\ne0$ on any nonzero rational zero.

\subsection{Simultaneous tests at the variable primes}

The following extra test uses a choice of either $d=a$ or $d=a+M$. With
\[
c=64 M a(a+M)^2(2M-1)
\]
use
\[
F=L^2+dT^2+M Z^2,\qquad H=1+cz^2 .
\]
For every $p\in\Sigma$ both $-d$ and $c/M$ are nonsquare units modulo $p$, the latter being $-a$ times a nonzero square there. If $z$ had negative valuation, then $H$ would have odd valuation with leading unit equal to the leading unit of $M$ times a nonsquare. An odd valuation on the form requires the last term to lead, giving the leading unit of $M$ times a square. Thus the test requires integrality at all designated primes simultaneously.

Conversely if $z$ is integral at all primes dividing $2dM$, the target is a local unit square there because $8dM$ divides $c$. At other primes the form represents everything locally by the same argument as above. Positivity and Hasse--Minkowski give rational representation, hence integer witnesses. This works also for $M=1$.

Call the fixed tests and this additional choice together the tests on $z$. They have two important properties.

\begin{itemize}
\item Over $D_J$ with $J\subseteq\Sigma$, any passing $z$ is an integer. Every possible denominator prime is ruled out. Every integer passes with integer witnesses.
\item If $t$ is a prime outside $P_0\cup\Sigma$, every $z\in\mathbb Z[1/t]$ passes with integer witnesses. The potential extra bad primes from $d$ cause no difficulty, since at least one of $a,a+M$ is prime to $t$.
\end{itemize}

The second choice of form is useful here. It removes any need to restrict the congruence classes of the designated primes.

\subsection{Universal polynomial systems}

For $i=0,1$ use the following fixed computably enumerable relation on integer pairs $(a,m)$. Decode $h=v_2(a)$ for positive $a$, check the tuple code and require $m$ to be the product of a subset $V\subseteq\Sigma$. Execute the specified program for $C_{i,V}$ on $x$ and accept upon membership. No test of monotonicity of the programs is needed. By the Davis--Putnam--Robinson--Matiyasevich theorem~\cite{MRDP} this relation is given by
\[
\exists z\in\mathbb Z^l,\quad f_i(a,m,z)=0
\]
for a fixed integer polynomial, using sign coding and four squares for the integer convention. In the first clause impose this equation, $mu=1$, and the tests on $m$ and every coordinate of $z$. Leave $u$ untested. Over $D_J$ for $J\subseteq\Sigma$ the tested coordinates are integers. An accepted product $m$ is invertible exactly when $V\subseteq J$. Conversely every such accepting instance gives a solution by using the integer witnesses and $u=1/m$. By monotonicity this is exactly $x\in C_{i,J}$.

Offer a second clause with tests on eight new coordinates and the equation
\[
2\sum_{j=1}^4 z_j^2+3\sum_{j=5}^8 z_j^2=1 .
\]
Over $D_J$ for $J\subseteq\Sigma$ this is impossible since all coordinates are integral. For $t$ outside $P_0\cup\Sigma$ write $(t^2-3)/2$ as four integer squares, take these four coordinates followed by $1,0,0,0$, and divide all eight by $t$. The second test property supplies the witnesses. Thus outside the designated lattice a single newly allowed prime suffices. Over every nonzero local $A$-algebra one can choose such a prime $t$ that maps to a unit, since the maximal ideal can contain at most one rational prime. Base change from $A[1/t]$ supplies an actual solution.

Encode each binary choice by an idempotent selector, multiplying the equations of the two branches by the selector and its complement. On domains this realizes exactly the given choice. The explicit local solutions also use selectors zero or one. This finishes the fixed polynomial systems, with parameters $M,a$ and fixed finite numbers of unknowns. No part of their format depends on the code.

\section{From equations to stable quotients}

Use the two systems of Section 14 with a common list of $d$ affine coordinates for the witnesses, appending unused coordinates as necessary. On $B=\mathbf P^2_U$ take the affine chart $[1:M:a]$. In $X=B\times_U\mathbf P^d_U$ denote the hyperplane at infinity in the second factor by $H_\infty$. Homogenize each system separately in the parameter and witness coordinates. Write $Z_0,Z_1$ for the resulting closed subschemes of $X$. They agree with the original systems on the product of the affine charts, which is all we need.

In $X\times_B Y=X\times_U\mathbf P^1_U$ use the closed relation
\[
R=(Z_0\times\{0\})\ \amalg\ (Z_1\times\{1\})\
\amalg\ (H_\infty\times\{\infty\}) .
\]
All products here are over $U$. The three sections are disjoint even after reduction. Apply Theorem 1 once. The resulting $G_0$ and all its quotient families are now fixed. The relative Quot and flag descriptions give the three prescribed quotient maps on $B$.

For any ring $D$ under $A$ and an input in the parameter chart, a quotient of $\mathcal G_b$ of the prescribed polynomial corresponds to a $D$-point of the second projective factor of $X$ over $b$. Factorization of the specified map to $\mathcal F_{i,b}$ says exactly that this point factors through $Z_i$, by the flag functor including nilpotents. Absence of maps to $\mathcal F_{\infty,b}$ on every geometric fibre is precisely disjointness from $H_\infty$ by the Hom assertion. This puts the whole morphism in the affine chart. Consequently the desired intermediate quotient exists exactly when the polynomial system has a solution over $D$.

Section 14 proves all the asserted answers. The positive cases over each fixed finite localization are computably enumerable by enumerating rational tuples with allowed denominators. Taking $\Sigma=\varnothing$ and a complete computably enumerable predicate gives undecidability over $A$ on the stated computable inputs. Even existence at every finite order of reduction, over every completion at a remaining prime and over the fraction field holds for these same inputs. The decision problem includes the fibrewise Hom avoidance condition. Dropping it would allow witnesses at infinity, where the affine reduction gives no equivalence. $\square$

\subsection{Global factorizations with one prescribed exceptional prime}

Fix any encoded input and either of the two maps. For each prime $t$ outside $P_0\cup\Sigma$, use the second clause from Section 14 with the fifth coordinate $1/t$. All other witnesses in its tests can be chosen integral by the common denominator construction. Use zero for unused coordinates and ordinary zero-one selectors. Thus the affine witness tuple has denominators dividing $t$. Writing it in projective coordinates and multiplying all homogeneous coordinates by $t$ gives a global $A$-point, since the fifth witness now has coordinate one. The homogenizing coordinate is exactly $t$.

This point lies in $Z_i$ over $A$. Indeed the equations vanish generically, hence identically by integrality of the base. It gives a global intermediate quotient $E_t$ factoring the specified positive map. Its determinantal Hom locus with $\mathcal F_{\infty,b}$ on the base is precisely the closed subscheme defined by $(t)$, by pulling back the hyperplane equation. In particular the exceptional fibre is reduced. For empty $\Sigma$, deleting \textbf{any one} remaining prime suffices to make avoidance possible, even on inputs for which global avoidance fails. This conclusion concerns the location of a new map after reduction. It does not require the new map to lift.

\subsection{A height consequence}

There is no total computable bound in terms of the input height for the least height of a successful intermediate quotient in the first decision problem over $A$, even on the fixed line with $\Sigma$ empty. Use the maximum absolute entry of primitive integer homogeneous coordinates on the indicated projective spaces, measuring the intermediate quotient in the second factor of $X$. Choose a complete computably enumerable predicate. A proposed bound would permit finite enumeration of all primitive tuples up to that bound. Each gives an $A$-point, and membership in $Z_0$ as well as invertibility of the homogenizing coordinate in $A$ can be tested exactly. Conversely every successful $A$-point appears via its primitive rational coordinates, since the primitive tuple defines an extension and separatedness gives uniqueness. This would decide the predicate. The obstruction therefore persists even though the ambient parameter schemes of all three quotients are smooth products of projective spaces.

\subsection{The Hom scheme at the exceptional prime}

Let $E_t$ be the global intermediate target already constructed
and let $D_j=A/(t^j)$ with $j\ge1$. The ideal $(t)$ defining
its Hom locus gives a distinction even between successive finite
thickenings at this single prime. Over the local ring $A_{(t)}$
the reduction of the first differential in Section 9 has kernel
dimension one over the residue field. Split off the invertible
minor there. The remaining column has entries generating $(t)$,
so it can be taken by invertible row operations to the column
with first entry $t$ and all other entries zero. Consequently
\[
 \Hom_{S_{D_j}}\bigl((E_t)_{D_j},
             (\mathcal F_{\infty,b})_{D_j}\bigr)
       \simeq \{z\in D_j:tz=0\}
       =t^{j-1}D_j .
\]
The isomorphism depends on choices of bases, while the vanishing
of the reduction map for $j>1$ does not. In particular the
nonzero map over the residue field cannot be lifted even to
order two, although there is a nonzero map over \emph{every}
finite thickening. Over $A$ there is no nonzero global map
since the Hom group is torsion-free and vanishes at the generic
point. This explains why a test of global Hom alone would
give a different decision problem.

\section{The graph polynomial of every successful quotient}
\label{sec:graph}
The negative degree result of Section 12 can be made precise.
We compute a grading of the entire discrete section scheme.
This supplies a positive decision result for a specified graph
polynomial alongside the undecidability result when that polynomial
may vary.

\subsection{The three exceptional line bundles}

Write $\beta:Y\to C\times B\times V$ for the composite blowdown
in Section 10. For the first blowup use the two exceptional
divisors $U_Q,U_O$ respectively over $Q$ and $O$. For the blowup
of the copy of $W$ over $V[2]$ use $U_W$. For the last blowup
write $U_f$ for its exceptional divisor over the disjoint union
of centres. When used on $Y$, these divisors denote total
pullbacks from the stages at which they were created. Take an
integer $k>0$ such that $\OO_E(kO)$ is very ample, for example
$k=3$. On the product before blowing up use the very ample
line bundle
\[
 \mathcal L=
 \OO_C(1)\boxtimes\OO_E(kO)\boxtimes
       \OO_{\PP^1_s}(1)\boxtimes
       \mathop{\boxtimes}\limits_{j=1}^r\OO_E(kO).
\]
We can choose positive integers $h,u,v,w$ for which the following
line bundle is very ample on $Y$,
\[
 \mathcal A=\beta^*\mathcal L^h\otimes
       \OO_Y\bigl(-u(U_Q+U_O)-vU_W-wU_f\bigr).
 \tag{16.1}
\]
Indeed take the product with $\PP^1_s$ throughout the construction
of the first stages. The negative of the exceptional divisor is
relatively ample at each step. Tensor with a sufficiently high
power of a very ample bundle from the preceding variety and take
a very ample power. Starting with $\mathcal L$ produces the
asserted integers. They are chosen before specifying any parameter.

\begin{lemma}\label{lem:degrees}
Let $\tau:B\to Y$ denote a section at an admissible parameter
with derivative tuple $\nu=(n_1,\ldots,n_r)$. Then
\[
 \tau^*U_Q=\{Q\}\times\PP^1_s,\quad
 \tau^*U_O=\tau^*U_W=\{O\}\times\PP^1_s,\quad
 \tau^*U_f=0
\]
as effective Cartier divisors.
\end{lemma}
\begin{proof}
At $Q$ the first image ideal on the graph is generated by $t_Q$.
At $O$ the image ideal for the other part of the first centre
is generated by $t$. The next image ideal is also generated by
$t$, because every direction equation vanishes on that entire
slice of the graph and the ideal includes $t$. This last generator
gives multiplicity one independently of how highly the section
is tangent to the equations for $W$. The graph misses both final
centres on its lift. The assertions follow since the exceptional
ideals are the extended centre ideals.
\end{proof}

Put $s(\nu)=\sum_j n_j^2$. We use the notation $s(\nu)$ only for
this integer, keeping $s$ without argument as the ruling coordinate.

\begin{proposition}[Degree and graph polynomial]\label{prop:hilb}
In the section Hilbert scheme using $\mathcal A$ on $Y$, the
polynomial of $\tau$ is
\[
       P_\nu(z)= z\bigl(hk(1+s(\nu))-2u-v\bigr)(hz+1).
       \tag{16.2}
\]
For a solution $(n,m)$ of $f=0$, the norm in this formula is
\[
 \begin{split}
 s(\nu)&=n^2+\sum_{j=1}^l m_j^2\\
 &\quad+\left(\sum_{i=0}^a n^{2i}\right)
              \left(\sum_{|\alpha|\le b}m^{2\alpha}\right).
 \end{split}
\]
All monomials are evaluated as polynomials, in particular with
constant monomial one.
\end{proposition}
\begin{proof}
Each output component on the graph is an integer multiplication
composed with translation, so the degree of the corresponding
pullback on $E$ is $k n_j^2$. This includes the constant case.
The pullback of (16.1) is an external product. Its factor on
$E$ has degree $hk(1+s(\nu))-2u-v$ by Lemma~\ref{lem:degrees},
and its other factor has degree $h$. Riemann--Roch for the two
curves and K\"unneth give (16.2). The graph is viewed as the
image of the section in $Y_e$, so this computation uses precisely
the polarization restricted from $Y$. The formula for $s(\nu)$
follows from the displayed coordinates of Lemma~\ref{lem:intdir},
where $F=1$ at the integer witness.
\end{proof}

\subsection{The finite pieces of the section functor}

\begin{corollary}
With the family and the polarization just fixed, for a given
polynomial $P(z)$ the part of the section scheme with that graph
polynomial is a finite \'etale $\QQ$-scheme. Its degree and its
entire map to $C$ can be computed by finite enumeration, with the
constants in (16.1) fixed. The same conclusion holds with a bound
on the leading coefficient in place of a specified polynomial.
\end{corollary}
\begin{proof}
The leading coefficient bounds $s(\nu)$ by (16.2), hence bounds
the absolute values of $n$ and all coordinates of $m$. Evaluate
$f$ on the resulting finite box and check (16.2). Section 11
identifies the result including its scheme structure. Each
retained pair gives one rational point over $n$.
\end{proof}

This separates three different choices of numerical data. The
fibre polynomial of a quotient on $S$ is constant throughout.
The polynomial of its graph on $B$ controls the witnesses by the
preceding result. A polynomial for a sheaf on $S\times B$ is a
third choice, discussed next.

\subsection{Fixing the polynomial on the larger product}

Fix any very ample bundle on $S\times B$. Let $R$ be a polynomial
in this polarization, and keep $P$ as the prescribed fibre
polynomial on $S$. Write $\mathcal T_R$ for the locus in
$\mathcal T$ where the total quotient has polynomial $R$.

\begin{proposition}
The locus $\mathcal T_R$ is a finite disjoint union of rational
points. Its image in the parameter line is finite. In particular
a single extra total Hilbert polynomial cannot suffice on an
infinite set of successful integer inputs.
\end{proposition}
\begin{proof}
The relative Quot scheme for $\mathcal G$ viewed on
$(S\times B)\times C$ over $C$ with polynomial $R$ is projective
of finite type. Its universal quotient is flat over this Quot
scheme. The open where its restrictions to the geometric fibres
of the parameter are vector bundles on $S\times B$ can be found
as follows. At a point of the product, a flat finitely presented
family whose fibre is free at the point is locally free there.
Lift a local basis and apply Nakayama, using flatness to see the
kernel vanishes. The complement of the resulting open has closed
image by properness. This gives precisely the claimed open after
any base change. On this open the fibre polynomial on $S$ is
locally constant after evaluating at a fixed rational point of
$B$. It is constant along each geometric copy of $B$ by
connectedness. The condition that it be $P$ gives a further
open and closed subscheme.

Every family on this locus is flat over the corresponding product
with $B$. In the other direction every family represented by
$\mathcal T_R$ is a vector bundle by the fibrewise description
and flatness over $B$ times the test scheme. It is therefore flat
over the test scheme. These constructions identify $\mathcal T_R$
with the indicated finite-type open. It is a quasi-compact open
subscheme of the disjoint union in Section 11, giving the result.
\end{proof}

\subsection{Smooth families with the same numerical invariants}

The obstruction is invisible to fibrewise numerical tests even
in a stronger sense. Fix a relatively very ample bundle on $Y$
over $C$. Its Hilbert polynomial on $Y_e$ is locally constant by
smoothness and projectivity, hence constant. Moreover all the
geometric fibres $Y_e$ are birational to the same
$B\times E^r$. On the complement of the two elliptic places they
are even isomorphic as schemes over the base. Their section
behaviour can nonetheless encode an arbitrary enumerable set.
The distinction between isomorphisms of abstract varieties and
isomorphisms over $B$ is essential to this formulation.

For a concrete example use $f(n,m)=n-m^2$. Among the integer
inputs the section scheme has an empty fibre at a negative
integer and at a positive nonsquare, one reduced point at zero,
and two reduced points at each positive square. The affine
equation has zero derivative in $m$ at $n=m=0$. The section
scheme still has zero tangent space there, including with the
parameter allowed to vary. The argument uses rigidity of the
pointed elliptic morphism, followed by the linear equation in
the direction chart. It does not use separability of the
polynomial equation for a fixed $n$.

With $f$ identically zero in $n,m$ the fibres over integer inputs
are infinite disjoint unions of rational points. Each Hilbert
polynomial still cuts out a finite part. Thus the union over
polynomials in Section 11 is necessary even without reference
to undecidability.

\subsection{Growth of the least graph polynomial}

Use the leading coefficient in (16.2) and denote its least value
at a successful input $n$ by $c(n)$. For an unsuccessful input
leave $c(n)$ undefined. For $R\ge0$ put
\[
    H(R)=\max\bigl(\{0\}\cup
      \{c(n): |n|\le R,\ n\in D\}\bigr).
\]
A computable bound on $H$ would decide $D$. In the universal
example one can arrange a stronger growth conclusion by choosing
the Diophantine presentation with an extra witness for the
output of a computation.

\begin{proposition}
There is a single choice of family in Theorem A for which $H$
eventually exceeds every total computable function
$\mathbb N\to\mathbb N$.
\end{proposition}

\begin{proof}
Enumerate deterministic programs with integer input and
nonnegative integer output. Regard a halt with missing output
as a halt with output zero. Instead of the membership set in
Section 12, take its graph with the output. That is, represent
the computably enumerable set of pairs
\[
     (2^j(2m+1),y),\qquad
     \text{program }j\text{ halts on }m\text{ with output }y .
\]
In the construction of Section 10 use $y$ as one of the integer
witness coordinates. All successful witnesses on the indicated
input have this same value of $y$, by uniqueness of $j,m$
and determinism. Thus $s(\nu)\ge y^2$. Formula (16.2) gives
$c(n)\ge y^2$ since $h,k$ are positive integers and the
constant contribution can be bounded as follows. If the additive
constant $h(hk-2u-v)$ is negative, increase $h$ in (16.1) by
tensoring with a large power of the globally generated bundle
$\beta^*\mathcal L$. This preserves very ampleness and achieves
$hk\ge 2u+v$ once for all.

Given a total computable $g$, choose a program $j$ computing
\[
            y(m)=1+\max_{0\le i\le m^2}g(i)
\]
on nonnegative inputs. For each sufficiently large integer $R$
choose the largest nonnegative $m$ with $2^j(2m+1)\le R$.
It tends to infinity with $R$, and
$R<2^j(2m+3)\le m^2$ eventually since $j$ is fixed.
This successful input yields $H(R)\ge y(m)^2>g(R)$ as claimed.
\end{proof}

Thus finite graph pieces can be listed exactly, while a search
through them on the first $2R+1$ integer parameters may have to
reach a leading coefficient larger than any prescribed computable
function of $R$. The growing quantity here concerns the minimum
over all witnesses for a given successful input, followed by a
maximum over a finite set of inputs.

\subsection{Grading by any ample bundle}

The preceding fast growth does not depend on the special
polarization used for the calculation. Fix any other ample
line bundle $\mathcal D$ on $Y$ and take $a>0$ large enough
that $\mathcal D^a\otimes\mathcal A^{-1}$ is ample. Restrict to
any section image and put $D',A'$ for the resulting divisor
classes of $\mathcal D,\mathcal A$. Then
\[
 a^2(D')^2-(A')^2=(aD'-A')\cdot(aD'+A')>0
\]
because both factors on the right are ample on the projective
surface $B$. The leading coefficients of the Hilbert polynomials
are half the corresponding self-intersections. If $H_{\mathcal D}$
is defined as above with $\mathcal D$ in place of $\mathcal A$,
taking minima and then maxima yields
\[
                  a^2 H_{\mathcal D}(R)\ge H(R).
\]
Apply the growth result to the computable function $a^2 g$.
Thus eventual domination is independent of polarization.
The explicit finite enumeration in (16.2) remains especially
useful for the chosen $\mathcal A$.

\section{Arbitrary fields via specialization}

This section and the next quantify the cost of varying the
source of a quotient. Let $k_0$ be $\QQ$ or a prime field of
positive characteristic not dividing $N_0$. Write $S_{k_0}$
for the corresponding surface of Theorem 1 and let $k$ be an
arbitrary extension field. The only characteristic restriction
in the argument below comes from fixing this arithmetic model.

Over $k_0$ the relative statement of Theorem 1 applies to
projective schemes and morphisms over $k_0$. In positive
characteristic take them as schemes over the closed point
of $U$ and use base change of that theorem. In characteristic
zero embed the three schemes projectively, using graph
embeddings into products to exhibit the two morphisms as
projections. Take their scheme-theoretic closures over $U$.
The maps to the ambient product factor through the appropriate
closures, by schematic density of the generic fibre in each
closure. Take the closure of the relation in the resulting
relative product. Then restrict Theorem 1 to the generic point.
In either case we get whole relative Quot and flag schemes and
the specified open and closed stable loci over $k_0$.
Only base change of the stable presentation is needed.

For a field extension $k/k_0$ we allow any two nonempty
projective schemes $X,Y$ and any closed subscheme
$R\subset X\times_k Y$, including the empty relation. We
seek one geometrically slope-stable source $G$ on $S_k$
with two entire Quot schemes $X,Y$ and flag scheme $R$, with
the specified two projections. We also ask for stable quotient
targets and the full determinantal incidence.

\subsection{The coefficient space}

Now let $X,Y,R$ be the prescribed data over $k$. Choose projective embeddings and finite lists of homogeneous and bihomogeneous equations cutting out the schemes, using the Segre embedding for the relation. Discard zero equations. For each remaining equation take the projective space of its coefficients over the prime field, and let $B$ be the product of these spaces. The empty product is a point. The coefficient lines determine a $k$-point $b$ of $B$. On the two products of $B$ with the ambient projective spaces let $\mathcal X,\mathcal Y$ be the schemes cut out by the corresponding universal equations. In $\mathcal X\times_B\mathcal Y$ impose the universal relation equations, obtaining $\mathcal R$. These schemes are projective over the prime field and specialize exactly to the given schemes, with all nilpotents. The first two total spaces are nonempty since their prescribed fibres are nonempty.

Apply the families result over the prime field and base change along $b$. The bundle $G=\mathcal G_b$ is geometrically stable and belongs to the smooth moduli locus $B_k$. The two Quot schemes and the flag are exactly the prescribed schemes. Their maps into stable moduli are closed immersions because they are the inclusions of fibres over a rational point of $B_k$ into the respective total loci after extension to $k$. Here the stable loci themselves commute with field extension by the framed torsor description. The product of the two fibre inclusions pulls back the determinantal ideal to the one defining $R$, so this is still the full Hom locus on their product. This proves the claimed realization over $k$. $\square$

\sectionlead{Example.} Choose an elliptic curve $X$ over $\mathbb C$ with transcendental $j$-invariant, let $Y=X$ and let $R$ be the $m$th thickening of the diagonal, cut out by the $m$th power of its ideal. On the fixed surface, two entire Quot schemes of one stable bundle are copies of this elliptic curve and the whole flag scheme is that thickened diagonal. Both classifying maps are closed immersions. The geometric points admitting nonzero maps do not distinguish $m$, whereas the flag and determinantal schemes do.

\sectionlead{Consequence for morphisms.} For any morphism $f:Y\to X$ between nonempty projective schemes over a field as above, use its graph in $X\times Y$. The relative Quot projection from the family of first targets over $X$, with polynomial $P_Y$, is exactly $f$. More generally the projection of every prescribed relation is such a relative Quot projection. This includes families with empty fibres and jumps in dimension.

\section{The exact number of deformation parameters}

There is a sharp converse to the coefficient construction. Suppose $k$ is algebraically closed. Define $\delta(X,Y,R)$ as the minimum transcendence degree over $k_0$ of a subfield $k_0\subset K\subset k$ over which the entire triple has a projective model. Isomorphisms of triples must respect both projections. This is finite, and one may take $K$ finitely generated by descending a finite list of equations for a model.

\sectionlead{Theorem 3.} On the fixed surface $S_k$,
\[
\min_G\dim_k\operatorname{Ext}^1(G,G)=\delta(X,Y,R).
\]
The minimum ranges over slope-stable bundles with two entire Quot schemes and their flag scheme realizing the triple. The same minimum holds even if arbitrary coherent sources are allowed. One can attain the minimum with a smooth moduli point, stable quotient targets, maximal-degree kernels and the prescribed determinantal Hom locus.

\sectionlead{Proof of the upper bound.} Choose a model over a finitely generated field $K$ attaining $\delta$. In Section 17 take equations of this model, and replace the product of coefficient spaces by the reduced closure $B'$ of the image of its $K$-valued point over the prime field. Restrict the universal equations to this projective integral scheme before applying the families theorem. Its function field is a subfield of $K$. Thus $\dim B'\le\delta$. The point maps to the generic point of $B'$, where the structure morphism to the perfect prime field is smooth. After passing to $k$, the chosen source lies at a smooth $k$-point of the open and closed locus $B'_k$. Its moduli tangent dimension is $\dim B'$. The tangent space of stable sheaf moduli there is $\operatorname{Ext}^1(G,G)$ by the deformation description of Section 8 and the identification of first-order flat deformations with self-extensions. In the latter identification multiplication by the infinitesimal parameter on an extension is the quotient map followed by the inclusion.

\sectionlead{Proof of the lower bound.} We allow even an arbitrary coherent source $G$ on $S_k$. Write $k_1\subset k$ for the algebraic closure of $k_0$ in $k$. Take $n$ sufficiently large that $G(n)$ is generated by global sections and $H^1(G(n))=0$. A basis of $H^0(G(n))$ gives an exact sequence
\[
0\to D\to\mathcal O_{S_k}(-n)^a\longrightarrow G\to0
\]
and hence a $k$-point of the projective Quot scheme $Q$ over $k_1$ for this presentation and Hilbert polynomial of $G$. The change-of-basis orbit $O$ in $Q_k$ has dimension
\[
h=a^2-\dim_k\operatorname{Hom}(G,G).
\]
Indeed its stabilizer identifies with the automorphisms of $G$ through their action on global sections, an open subset of the endomorphism space. The reduced orbit is irreducible and locally closed. At any of its closed points the Zariski tangent space of $Q_k$ has dimension
\[
\dim_k\operatorname{Hom}(D,G)
=h+\dim_k\operatorname{Ext}^1(G,G).
\]
Here we use the Quot tangent formula and apply $\operatorname{Hom}(-,G)$ to the presentation. The terminal term $\operatorname{Ext}^1(\mathcal O(-n)^a,G)$ vanishes by the twist choice. See Huybrechts and Lehn, Section 2.2~\cite{HL} for the tangent formula.

Embed $Q$ projectively over $k_1$. Choose $h$ hyperplanes defined over $k_1$ whose intersection meets $O$ and cuts every component of $Q_k$ properly, missing those of dimension below $h$. To justify the simultaneous choice, a general tuple over $k$ cuts every component and the orbit closure in the expected dimension, and misses the boundary of the orbit since that boundary has dimension below $h$. This follows by successive avoidance of components, upper semicontinuity of projective fibre dimensions and the projective dimension theorem. The orbit closure has dimension $h$, so the intersection with it is nonempty. The parameter space is a product of dual projective spaces and its $k_1$-points are Zariski dense even over $k$, since $k_1$ is infinite. For $h=0$ no cuts are needed.

Take a $k$-point of the intersection with $O$. Every component of $Q_k$ through it has dimension at most $h+\dim_k\operatorname{Ext}^1(G,G)$ by the tangent computation. Consequently the cut scheme at this point has dimension at most $\dim_k\operatorname{Ext}^1(G,G)$. The residue field of its image in the cut scheme over $k_1$ has transcendence degree at most this dimension. Indeed the reduced closure of that image has dimension equal to the transcendence degree, and after extension to $k$ is integral of the same dimension, since $k_1$ is algebraically closed. It contains the chosen closed point.

The universal quotient over that residue field becomes isomorphic to $G$ over $k$, since the point was chosen on the orbit. Its two Quot schemes and their flag scheme therefore give a model of the triple over the residue field. As $k_1/k_0$ is algebraic, this proves the required lower bound. $\square$

In the elliptic example of Section 17 the minimum is exactly one. The $j$-invariant of the curve, equivalently of its Jacobian, must belong to any field of definition. A Weierstrass equation over an algebraic extension of $\mathbb Q(j)$ gives a model of the curve and the diagonal thickening. More generally a rigid stable source exists over an algebraically closed field exactly when the triple descends to the algebraic closure of the prime field.

\section{Differentiable and holomorphic sections}
\label{sec:comparison}
Return to the morphism $q:Y\to C\times B$ of Section 10 and
take complex points. The distinction between a regular section
and a rational section has a second counterpart, between
holomorphic and differentiable sections. This time we can ask
for a \emph{single} differentiable section on the entire parameter
space. We regard the source and target as smooth real manifolds.
A differentiable section here is a $C^\infty$ right inverse of
the indicated map.

\begin{theorem}
The map $q$ has a differentiable section on $C\times B$ whose
restriction to a neighborhood of the inverse images of $O$ and
$Q$ in $C\times B$ is holomorphic. Its blowdown to $V$ can be
taken null-homotopic. More generally that blowdown can have
the homotopy class pulled back from any prescribed smooth map
$E\to V$.

For a fixed $e\in C(\CC)$, a holomorphic section on $B$ exists
exactly at the integer inputs specified in Theorem A. Thus
no algorithm on integer inputs can decide existence of a
holomorphic section in the complete example, even with this
uniform differentiable splitting.
\end{theorem}

\begin{proof}
Take disjoint discs about $Q$ and $O$ on $E$. Choose a smooth map
$g:E\to V$ equal to $O^r$ near $Q$ and to $(R,O,\ldots,O)$ near
$O$. A smooth path in $V$ between these two values composed with
a real bump function supported in the second disc, equal to one
near its centre, gives a null-homotopic example.

To modify a prescribed map, shrink the discs to have the image
of each in a coordinate ball. Use convex coordinates in that ball
and a cutoff function to make the map constant in a smaller disc,
equal to its value at the centre. This change is a homotopy.
On a still smaller disc change that constant to the desired value
near the centre by a path and a cutoff as above. Following the
path only up to a fraction of its full length gives a homotopy
relative to the exterior. The operations in the two discs have
disjoint supports.

Use the graph of this map independent of $s,e$. Near $Q$ it is the
first local graph of Section 10. Near $O$ it is the second local
graph of that section. Both have holomorphic lifts there, uniformly
over $C$. Off these two places the blowdown is an isomorphism.
Consequently the three lifts agree on their overlaps and glue
to the required differentiable section.

Both $B$ and $Y_e$ are complex projective varieties. A holomorphic
section is algebraic by the projective comparison theorem
\cite{GAGA}, for instance by algebraizing its graph. The section
identity is an equality of algebraic morphisms since it holds
on all complex points of the reduced domain. Conversely the
analytification of each algebraic section is holomorphic. Apply
Section 10.
\end{proof}

There is also a bundle interpretation. Pulling the universal
target on $S\times Y$ back by the product of the identity on
$S$ and the differentiable section gives a differentiable
quotient of the underlying complex vector bundles. On each
slice $S\times\{(e,b)\}$ this map is the original holomorphic
quotient, so all fibre conditions on $S$ continue to hold.
For a holomorphic vector bundle quotient on $S\times B$,
projective comparison algebraizes both the bundle and its map.
Surjectivity and local freeness can be tested after analytification,
or by the rank loci at complex points. Thus the same distinction
persists for the quotient maps themselves.

\subsection{A marked cohomology ring}

Over $\CC$, write $q_e:Y_e\to B$ for the projection.
A useful invariant of such a morphism consists of the integral
cohomology ring of the source together with
\[
 q_e^*:H^*(B,\ZZ)\to H^*(Y_e,\ZZ).
\]
We can mark this invariant by the restrictions of any chosen
global cohomology classes on $Y$, for example the exceptional
divisors, a polarization and all Chern classes of the relative
tangent bundle over $C$.

\begin{proposition}
These marked invariants are isomorphic for all $e\in C(\CC)$.
Every $q_e^*$ has a retraction of integral graded rings.
\end{proposition}
\begin{proof}
The map to $C$ is a proper smooth submersion by Section 10.
For two distinct parameters join them by a smooth embedded arc
and choose a Riemannian metric on $Y$. The orthogonal complements
of the kernels of the differential give smooth horizontal lifts
of tangent vectors on the arc. Lifting the motion along the arc
defines diffeomorphisms from the initial fibre to the remaining
fibres. Indeed the lifts exist for the whole interval by
compactness and smooth dependence for ordinary differential
equations, and reversed motion gives the inverses.

The maps from the initial fibre to $Y$ obtained in this way give
a homotopy. All the indicated markings come from classes on $Y$,
including the pullbacks from $B$. This proves the isomorphism.
Pullback by any differentiable section gives a retraction.
\end{proof}

The proof concerns cohomology with marked classes. It need not
identify the maps to $B$ up to isomorphism over $B$. In particular
it uses the smoothness of $Y\to C$, with no submersion hypothesis
on $q$.

\subsection{Explicit Betti numbers}

For a compact smooth complex variety $Z$ put
\[
 b(Z)=\sum_{j\ge0}\operatorname{rank}H^j(Z,\ZZ)\,t^j,\quad
 P_d=1+t^2+\cdots+t^{2d},\quad T_d=P_{d-1}-1\ (d\ge1).
\]
Thus $T_1=0$. Put $A_d=(1+t)^{2d}$ and $N=4^r$.
Here $l,r$ have the values in the embedding of Section 10.

\begin{proposition}
The integral cohomology of every $Y_e$ is torsion-free, and
\[
\begin{split}
 b(Y_e)={}&P_1\bigl(A_{r+1}+(1+N)T_{r+1}
                     +N T_{r+1-l}P_l\bigr)\\
 &+t^2\bigl(A_r+T_r+N(P_r+T_{r-l}P_l)\bigr).
\end{split}
\]
\end{proposition}

\begin{proof}
We recall the additive blowup formula and its integral content,
using the projective bundle and Gysin descriptions as in
\cite{Complex}. For a smooth centre $Z\subset X$ of complex
codimension $d$, write $\pi:\widetilde X\to X$ for the blowup,
$j:F\hookrightarrow\widetilde X$ for its exceptional divisor and
$p:F\to Z$ for projection. Put $\xi=c_1(\OO_F(1))$ on the
projectivized normal bundle, with lines as points.

The cohomology of $\widetilde X$ is a direct sum of
$\pi^*H^*(X,\ZZ)$ and the images
\[
           j_*(\xi^{i-1}p^*H^{*-2i}(Z,\ZZ)),
                   \qquad 1\le i<d.
\]
Indeed, the relative cohomology groups for $(X,Z)$ and
$(\widetilde X,F)$ identify because the quotient spaces obtained
by collapsing the respective closed subsets are homeomorphic.
The pairs are smooth closed submanifold pairs, so these quotients
compute the relative groups. In the long exact sequences, the
pullbacks on $X$ and $Z$ are injective, by degree one and integral
Poincar\'e duality for $\pi$, and by the projective bundle formula
for $p$. Consequently restriction induces an isomorphism of their
cokernels. Explicitly, the connecting image of a class on $F$
corresponds to a relative class for $(X,Z)$ mapping to zero
on $X$ by injectivity on $X$. Subtract the pullback of a class
on $Z$ to get a restriction from $\widetilde X$. If a restriction
is already pulled back from $Z$, that class on $Z$ has zero
connecting image and comes from $X$. After subtraction the class
on $\widetilde X$ comes from relative cohomology and hence from
$X$. This proves both directions. Since $j^*j_*$ is multiplication
by $-\xi$ by the normal line formula, the displayed summands
give a basis over the cohomology of $Z$ for that cokernel.
This proves the formula with integral coefficients.

Apply it first before taking the product with $\PP^1_s$.
The initial variety has polynomial $A_{r+1}$. There are $1+N$
point centres of codimension $r+1$ and then $N$ copies of
$\PP^l$ of codimension $r+1-l$. This accounts for the first
line by K\"unneth. The final centres have codimension two.
The component over $Q$ is the blowup of $E^r$ at one point.
The other $N$ components are copies of $\PP^r$ blown up in
the smooth embedded $\PP^l$, since strict transform of the
exceptional divisor agrees with this blowup by the charts of
Section 10. Their contributions give the second line. The
projective spaces and elliptic products have torsion-free
integral cohomology, so every step preserves this property.
\end{proof}

\section{Varying an entire set of integer inputs}
\label{sec:multi}

Many parameters can be used at once. This yields decision
problems of higher arithmetical complexity with a single smooth
family. For example, the Zariski density of the successful
parameters on a varying line will be complete at the second
universal level of the arithmetical hierarchy.

\subsection{A product of parameter lines}

Fix $d\ge1$ and write $C_d=(\PP^1)^d$ with affine coordinates
$e_1,\ldots,e_d$. The points of $\ZZ^d$ are always taken in the
product of the finite charts.

\begin{theorem}
For any computably enumerable $D\subseteq\ZZ^d$, Theorems A
and B concerning the existence and classification of quotients
hold over $C_d$ with this input set. In particular the relative
Quot scheme is smooth and projective over $C_d$ with geometrically
integral fibres, the two uniform local sections still exist, and
the scheme of global quotients is
\[
  \coprod_{\substack{(n,m)\in\ZZ^{d+l}\\ f(n,m)=0}}\Spec\QQ
       \longrightarrow C_d
\]
for a chosen integer Diophantine presentation $f$. No point of
this scheme maps to the boundary of the parameter chart.
The polarized surface $(S,H)$ is unchanged.
\end{theorem}
\begin{proof}
Use $F=1+f^2$ on the product of the finite charts of
$C_d\times\PP^l$. For the $d$ separate parameter blocks and the
one block of witnesses choose a multidegree $(a_1,\ldots,a_d,b)$
strictly larger in each block than the corresponding degree of
$F$. In that multidegree take the homogenizations of
\[
             F,\quad e_i F\ (1\le i\le d),\quad
                            m_j F\ (1\le j\le l),
\]
and all monomials of the given multidegree. The last block again
embeds the entire product, even where every preceding section
vanishes. The first section vanishes on every hyperplane at
infinity and where $F=0$. In its nonvanishing chart the entries
include all the $e_i,m_j$ and $1/F$. Precisely as in
Lemma~\ref{lem:intdir}, integral directions are exactly the
desired witnesses. The all-zero direction never occurs in this
chart.

The graph of the embedding over $C_d$ is smooth over $C_d$.
The relative coordinate proof for the blowups in Section 10
used only smoothness of the ambient schemes and centres over
the parameter space. Apply it over $C_d$ with the new value
of $r$. The derivative tuple is still indexed by the output
copies of $E$ and the maps are still integer multiplications
after fixing the value at $Q$. The two local sections work
unchanged. In the first-order argument the first $d$ affine
direction equations are $x_i-e_i=0$. Divisibility by $t$ in
the chart of the blowup forces every parameter deformation
to vanish. The graph functor and tangent calculation prove
the asserted scheme description.

Finally $C_d\times B$ and the total space of the blowups
are projective and geometrically integral. Applying the
consequence of Theorem 1 gives the claimed stable bundles and
moduli components. A differentiable section over the whole
product also follows from the construction of Section 19.
\end{proof}

\subsection{Complexity on a family of parameter lines}

Use two parameter lines with coordinates $(j,n)$.
Fix an effective enumeration of programs on signed integer
inputs, with codes in $\mathbb N$. Allow repetitions. For each
code $j$ denote by $W_j$ the set of inputs on which the program
halts. Each computably enumerable set of integers occurs. For
the following reductions we use ordinary program texts as codes,
so one can computably insert a given integer constant into
a fixed program and obtain its code.

Apply the theorem to
\[
            D=\{(j,n):j\in\mathbb N,\ n\in W_j\}.
\]
One family now works for all codes $j$. For a given $j$ the
successful inputs on the second line are exactly $W_j$. This
assertion about the set of parameters is independent of the
multiplicities with which integer witnesses occur. In particular,
the issue of whether an arbitrary enumerable relation admits
a Diophantine representation with finitely many witnesses over
each successful input does not arise.

For precision, a set belongs to $\Pi^0_2$ if its membership
predicate is of the form
\[
                 \forall u\in\mathbb N\ \exists v\in\mathbb N
                                 \quad R(x,u,v)
\]
with $R$ computable. Its complement belongs to $\Sigma^0_2$.
Completeness means membership in the stated class together with
a computable many-one reduction from every set in the class.
For finite tuples of natural numbers we use any effective coding
with effective decoding. For signed integers we fix a computable
bijection $\nu:\mathbb N\to\ZZ$.

\begin{proposition}
For the preceding family the following two questions on the
integer code $j$ are both $\Pi^0_2$-complete.
\begin{enumerate}
\item Is the image of the geometric section scheme on the
second parameter line Zariski dense?
\item Does a global quotient exist at every integer parameter
on that line?
\end{enumerate}
Finiteness of the image is $\Sigma^0_2$-complete. These statements
hold with the global quotients taken over any fixed field of
characteristic zero, with the image interpreted geometrically.
\end{proposition}

\begin{proof}
The Zariski closure of an infinite set of distinct rational
points of a projective line is the whole line since every proper
closed subset is finite. By the description of the section
scheme there are no other successful geometric inputs. Thus
the first question is infinitude of $W_j$. It has the form
\[
 \forall h\ \exists s \quad
 \#\{i\le s:\text{program }j\text{ halts on }\nu(i)
                         \text{ by step }s\}\ge h .
\]
The second has the form
\[
 \forall i\ \exists s\quad
    \text{program }j\text{ halts on }\nu(i)\text{ by step }s .
\]
The inner tests use only finitely many steps. This proves both
upper bounds.

Given $R$ as above and an input $x$, produce the following single
program. On input $\nu(i)$ search in parallel for a witness
$v_u$ to $R(x,u,v_u)$ for each $0\le u\le i$. Halt when all
these finitely many searches succeed. Its code is computable
from $x$. If the universal sentence is true, every input is
accepted. If it is false, take the first failed $u$. Only the
finitely many inputs $\nu(i)$ with $i<u$ are accepted. Thus
the same map of codes proves both hardness assertions, even
under a promise that the image is finite or contains every
integer. Taking complements gives the claim about finiteness.
Independence of the field was proved in the section calculation.
\end{proof}

\subsection{Images and closures}

In this application the image is a set of rational points,
even over an uncountable field. Density need not imply the
existence of a section at the generic parameter. Indeed the
scheme over that parameter is always empty because its affine
coordinate is transcendental, whereas all points of the
section scheme map to integers. The same conclusion applies
after any extension of the function field.

There is no conflict with constructibility for morphisms of
finite type. When the successful set on a line is infinite, the
section scheme above the line is an infinite disjoint union of
points. Its map to the line is locally of finite type and fails
to be quasi-compact. Any single finite collection of graph
polynomials gives a finite image. The degree calculation of
Section 16 extends directly, replacing $n^2$ by $\sum_i n_i^2$
in the norm and the single sum of monomials in the parameter by
\[
                   \prod_{i=1}^d\left(\sum_{j=0}^{a_i}n_i^{2j}\right).
\]
The line bundle on the parameter product can be taken to be
the exterior product of the hyperplane bundles, whose restriction
on each individual section is trivial. The same finite
enumeration therefore computes every bounded part of the image.
The density problem concerns their increasing union.


\begin{thebibliography}{99}
\raggedright
\bibitem{DPR}
M. Davis, H. Putnam and J. Robinson.
The decision problem for exponential Diophantine equations.
\emph{Ann. of Math.} (2) \textbf{74} (1961), 425--436.
\href{https://doi.org/10.2307/1970289}{doi:10.2307/1970289}.

\bibitem{Ganz}
D. Ganz.
Complete evaluation kernels and prescribed moduli of stable bundles on surfaces.
\href{https://hexagonmath.org/pdf/2612.01901v1}{Hexagon 2612.01901v1} (2026).

\bibitem{Hartshorne}
R. Hartshorne.
\emph{Algebraic Geometry}.
Graduate Texts in Mathematics 52. Springer, 1977.

\bibitem{Hille}
L. Hille.
Moduli of representations, quiver Grassmannians, and Hilbert schemes.
\href{https://arxiv.org/abs/1505.06008}{arXiv:1505.06008} (2015).

\bibitem{Complex}
D. Huybrechts.
\emph{Complex Geometry. An Introduction}.
Universitext. Springer, 2005.

\bibitem{HL}
D. Huybrechts and M. Lehn.
\emph{The Geometry of Moduli Spaces of Sheaves}.
Second edition. Cambridge University Press, 2010.
\href{https://doi.org/10.1017/CBO9780511711985}{doi:10.1017/CBO9780511711985}.

\bibitem{KR}
K. H. Kim and F. W. Roush.
Diophantine undecidability of $\CC(t_1,t_2)$.
\emph{J. Algebra} \textbf{150} (1992), 35--44.

\bibitem{Langer}
A. Langer.
Semistable sheaves in positive characteristic.
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v159-n1-p04.pdf}{\emph{Ann. of Math.} (2) \textbf{159} (2004), 251--276}.

\bibitem{Mat}
Yu. Matiyasevich.
The Diophantineness of enumerable sets.
\emph{Dokl. Akad. Nauk SSSR} \textbf{191} (1970), 279--282
(in Russian).

\bibitem{Milnor}
J. Milnor.
\emph{Morse Theory}.
Annals of Mathematics Studies 51. Princeton University Press, 1963.

\bibitem{Nitsure}
N. Nitsure.
Construction of Hilbert and Quot schemes.
\href{https://arxiv.org/abs/math/0504590}{arXiv:math/0504590} (2005).

\bibitem{MRDP}
B. Poonen.
\href{https://math.mit.edu/~poonen/papers/aws2003.pdf}{Hilbert's tenth problem over rings of number-theoretic interest}.
Arizona Winter School notes, 2003.

\bibitem{Poonen}
B. Poonen.
\href{https://math.mit.edu/~poonen/papers/Kim-Roush.pdf}{Undecidability of polynomial equations over $\CC(t_1,t_2)$ (work of Kim and Roush)}.
Lecture notes, 2009.

\bibitem{Reineke}
M. Reineke.
Every projective variety is a quiver Grassmannian.
\href{https://arxiv.org/abs/1204.5730}{arXiv:1204.5730} (2012).

\bibitem{Ringel}
C. M. Ringel.
\href{https://www.math.uni-bielefeld.de/~ringel/opus/grass.pdf}{Quiver Grassmannians for wild acyclic quivers}.

\bibitem{GAGA}
J.-P. Serre.
G\'eom\'etrie alg\'ebrique et g\'eom\'etrie analytique.
\href{https://numdam.org/articles/10.5802/aif.59/}{\emph{Ann. Inst. Fourier} \textbf{6} (1956), 1--42}.

\bibitem{Hasse}
J.-P. Serre.
\emph{A Course in Arithmetic}.
Graduate Texts in Mathematics 7. Springer, 1973, Chapter IV.

\bibitem{Silverman}
J. H. Silverman.
\emph{The Arithmetic of Elliptic Curves}.
Second edition. Graduate Texts in Mathematics 106. Springer, 2009.

\bibitem{Stacks}
The Stacks Project Authors.
\emph{The Stacks Project}.
\href{https://stacks.math.columbia.edu/tag/0806}{Tag 0806}, universal property of blowing up.

\bibitem{CM}
A. V. Sutherland.
\href{https://math.mit.edu/classes/18.783/2013/LectureNotes22.pdf}{The Hilbert class polynomial}.
MIT 18.783, Elliptic Curves, Lecture 22, 2013.

\bibitem{Vakil}
R. Vakil.
Murphy's law in algebraic geometry. Badly-behaved deformation spaces.
\href{https://arxiv.org/abs/math/0411469}{arXiv:math/0411469} (2004).
\end{thebibliography}
\end{document}